\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,enumitem,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{HTML}{12304B}\definecolor{teal}{HTML}{096359}\definecolor{rust}{HTML}{934526}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={The coheight-one overlap at every odd prime},pdfauthor={Aditya Bhattad},
  pdfsubject={An integral splitting torsor, the rational comparison map, and obstructions to finite assembly}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{marine}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.5ex plus .5ex minus .2ex}{-.8em}{\normalfont\bfseries\color{teal}}}
\makeatother
\setlist{itemsep=.25em,topsep=.2em,leftmargin=1.7em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\Zp}{\Z_p}\newcommand{\Qp}{\Q_p}\newcommand{\Fp}{\F_p}
\newcommand{\cA}{\mathcal A}\newcommand{\cC}{\mathcal C}\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}\newcommand{\cF}{\mathcal F}\newcommand{\cG}{\mathcal G}\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}\newcommand{\cL}{\mathcal L}\newcommand{\cM}{\mathcal M}\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}\newcommand{\cJ}{\mathcal J}\newcommand{\cR}{\mathcal R}\newcommand{\cP}{\mathcal P}\newcommand{\cT}{\mathcal T}\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}\newcommand{\cY}{\mathcal Y}\newcommand{\cZ}{\mathcal Z}
\newcommand{\fm}{\mathfrak m}\newcommand{\fa}{\mathfrak a}\newcommand{\fp}{\mathfrak p}
\newcommand{\Lie}{\operatorname{Lie}}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Pic}{\operatorname{Pic}}\newcommand{\Spd}{\operatorname{Spd}}\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\cofib}{\operatorname{cofib}}\newcommand{\fib}{\operatorname{fib}}\newcommand{\colim}{\operatorname{colim}}
\newcommand{\Tot}{\operatorname{Tot}}\newcommand{\res}{\operatorname{res}}\newcommand{\Thick}{\operatorname{Thick}}
\newcommand{\RG}{R\Gamma}\newcommand{\RHom}{R\!\operatorname{Hom}}\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\spl}{\mathrm{spl}}\newcommand{\perf}{\mathrm{perf}}\newcommand{\cts}{\mathrm{cts}}
\newcommand{\LK}[1]{L_{K(#1)}}
\newcommand{\Ospl}{\cO^{\spl}}\newcommand{\Mperf}{M^{\perf}}\newcommand{\Lhat}{\widehat L}\newcommand{\Bhat}{\widehat B}
\newcommand{\Chat}{\widehat{\cC}}\newcommand{\Ahat}{\widehat{\cA}}

\newcommand{\repourl}{https://github.com/pissedmf/coheight-one-overlap}

\newcommand{\cV}{\mathcal V}

\begin{document}
\thispagestyle{plain}
{\color{marine}\huge\bfseries The coheight-one overlap\\[2pt] at every odd prime\par}
\medskip
{\color{teal}\large An integral splitting torsor, the rational comparison map,\\ and obstructions to finite assembly\par}
\medskip
{\sffamily\bfseries Aditya Bhattad}\enspace {\small\sffamily \quad$\cdot$\quad 4 January 2027 \quad$\cdot$\quad \href{\repourl}{accompanying code}}\par
\smallskip
{\small\sffamily\color{teal}Research, exposition and Lean formalization by Grok 5 in Grok Build}

\begin{abstract}\noindent
We compute the continuous cohomology of the Morava stabilizer group $P_n$ with coefficients in the ring $\pi_0$ of Torii's spectrum $B=\LK{n-1}(E_n\wedge E_{n-1})$, integrally and for every odd prime $p$ and height $n\ge3$. Besides two copies of $A=\pi_0E_{n-1}$, the answer consists of explicit $p$-power torsion modules cut out of the exterior algebra on $\Lie(\cH^\vee)$, where $\cH$ is the universal deformation of height $n-1$. It follows that the comparison between $B^{hP_n}$ and its completed counterpart is a rational equivalence. Consequently the rational coheight-one comparison formula previously known at generic primes holds, and weak chromatic splitting fails, at every odd prime and every height $n\ge3$. The same torsion modules obstruct finite assembly of the overlap for all $n>p\ge5$. At $n=p$ we identify the attaching map in the completed model, determine when finite assembly is possible, and construct an exotic Picard element. We also give partial results in higher coheight. The results depend on several preprints. An accompanying Lean development checks their algebraic and arithmetic core.
\end{abstract}

\section{Introduction}

\subsection{Background}

Let $S$ be the $p$-complete sphere, $D_r=\LK rS$, $L_r$ localization at $E(r)$, and for $n\ge3$ put $d=n-1$ and $X=L_dD_n$. Hopkins' chromatic splitting conjectures \cite{Hov,BB} concern the unit $L_dS\to X$: the weak form asks for a retraction, the strong form for a specific decomposition of $X$. A sensitive invariant is the canonical map
\[
\tau_X\colon L_0X\longrightarrow L_0\LK dX .
\]
At height three and $p\ge5$, \cite{R} showed that $\tau_X$ is nonzero in degree $-3$. We compute $\tau_X$ completely. In suitable generators $u_{r,i}\in\pi_{1-2i}L_0D_r$ of the exterior algebras computed in \cite{BSSW}, the generator $u_{n,1}$ maps to a new exterior generator over the image of $\pi_*L_0D_d$, $u_{n,i}$ maps to the image of $u_{d,i}$ for $2\le i\le d$, and $u_{n,n}$ maps to zero.

The computation has two halves. On a \emph{completed} model $\Ahat$ of $\LK dD_n$, built from the completion $\Bhat$ of Torii's spectrum in \cite{BMR}, the formula holds at every prime by an extension of the geometric comparison of \cite{R} (Appendix~\ref{app:completed}). Passing to the actual spectrum $\LK dD_n$ requires control of $B^{hP_n}$. For $p>n+1$ this is supplied by \cite{F}. For $n\ge p$ extra classes appear modulo $p$, in line with \cite[Rem.~1.6.2]{BMR}, and the main body of the paper determines their integral structure.

\subsection{Results}

The extra classes come from the cohomology of the group $T_p\cH$ of translations acting on splittings of the connected--\'etale sequence over the coefficients of $B$. Our main observation is that this torsor can be analysed directly over the deformation ring $A$, where the principal units of the \'etale framing group act on each exterior power through a nontrivial character.

\begin{itemize}
\item \textbf{Structure theorem} (Theorem~\ref{thm:struct}). For odd $p$ and $n\ge3$, $H^i(P_n,\pi_0B)$ equals $A$ for $i=0,1$, and otherwise is the sum of modules
\[
\Bigl(N_s\otimes\textstyle\bigwedge^b\Lie(\cH^\vee)\Bigr)\Big/p^{1+v_p(w)}
\]
in degree $s+b+1$, one for each pair $(s,b)\ne(0,0)$ with $s\in\{0,n\}$, $0\le b\le n-2$ and $p-1\mid w$, where $w=b$ if $s=0$ and $w=b-d$ if $s=n$. Here $N_0$ is trivial and $N_n$ is the integral Heyer--Jacquet line.
\item \textbf{Rational comparison} (Theorems~\ref{thm:rateq}, \ref{thm:main}). The map $\LK dD_n\to\Ahat$ is a rational equivalence for every odd $p$ and $n\ge3$. Hence the formula for $\tau_X$ holds in that range, and $L_dS\to X$ has no retraction, also after smashing with a finite type-zero spectrum. At every prime, including $2$, the classical wedge decomposition fails (Appendix~\ref{app:conseq}). For $n<p$ the comparison is an integral equivalence (Corollary~\ref{cor:small}), as predicted by \cite[Conj.~1.1.1]{BMR}.
\item \textbf{Non-assembly} (Theorem~\ref{thm:assembly}). For $p\ge5$ and $n>p$, $\LK dD_n$ is not in the thick subcategory generated by $D_d$. On the stratum of height $d-1$, constituents twisted by $\nu^{-1}$ and by $\nu$, with $\nu$ the mod-$p$ reduced norm, occur in opposite parities and cannot cancel. An Euler characteristic handles most heights at $p=3$ (Proposition~\ref{prop:euler}). At $n=p$ the same holds for every odd $p$, and for a finite input exactly when its type is less than $p-1$ (Appendix~\ref{app:lines}).
\item \textbf{Height $p$} (\S\ref{sec:attaching}). We compute the order of the Heyer--Jacquet class of \cite[Rem.~3.6.12]{BMR} and identify the attaching map in the triangle of \cite[Thm.~5.2.10]{BMR}, restricted to $C_p$, with $\beta_1^{(p+1)/2}$. We deduce an exotic element of the $K(p-1)$-local Picard group and the failure of weak splitting at $n=p$ for Moore spectra and other finite inputs.
\item \textbf{Higher coheight} (\S\ref{sec:coheight}). For $p>n+1$ and $t<n$, the rationalized $\pi_*\LK tD_n$ admits an algebra retraction under which $\pi_*L_0D_n\to\pi_*L_0\LK tD_n$ becomes restriction of stable primitives.
\item \textbf{Determinant twists} (Appendix~\ref{app:twist}). Invertible $K(n)$-local spectra whose Morava module is twisted modulo $p$ by a power of the reduced norm have finitely generated homotopy groups, and distinct twists generate distinct thick subcategories.
\end{itemize}

\subsection{Method}

Adjoin to $\pi_0B$ a framing of the \'etale Tate module and then a splitting of $0\to\cH\to\cG\to\Qp/\Zp\to0$. The resulting ring has perfect special fibre, so it is equivariantly a power series ring over Witt vectors and its $P_n$-cohomology is concentrated in degrees $0$ and $n$. A tame central scalar forces the translation group to act trivially on the top line. Descending along the torsor produces $\bigwedge^\bullet\Lie(\cH^\vee)$ in two disjoint ranges, and descending along the \'etale framing turns every nontrivial weight into torsion. The characteristic-$p$ analogue over Artin rings appears in \cite[\S7]{F}.

\subsection{Status}

The arguments below take as given the results of the preprints \cite{BMR,BSSW,FG,F,FA,R,SO,W,BS}. All other steps are proved here; those of a more technical or auxiliary nature are collected in Appendices~\ref{app:tower}--\ref{app:twist}. Section~\ref{sec:outlook} lists the dependencies of each result. No claim of priority is made. Section~\ref{sec:formal} describes which steps have been checked in Lean and records how this paper was produced.

\section{The integral splitting torsor}\label{sec:torsor}

Throughout Sections~\ref{sec:torsor}--\ref{sec:rational}, $p$ is an odd prime, $n\ge3$, $d=n-1$ and $c=d-1$.

\subsection{Groups, fields and coefficient rings}

Let $k=\F_{p^{nd}}$, $\Delta=\Gal(k/\Fp)$, and let $\mathbb H_r$ be the Honda formal group of height $r$ over $k$, viewed also as a $p$-divisible group. Write $P_r=\operatorname{Aut}_k(\mathbb H_r)$, $N_r\colon P_r\to\Zp^\times$ for the reduced norm, $S_n^0=\ker N_n$, $P_n^1=N_n^{-1}(\mu)$ where $\mu=\mu_{p-1}\subset\Zp^\times$, $\Gamma_r=P_r\rtimes\Delta$ and $\Gamma=\Gamma_n\times_\Delta\Gamma_d$. Let $\gamma=1+p$, a topological generator of $1+p\Zp$.

Let $E_r=E_r(k)$ be Morava $E$-theory. Put
\[
A=\pi_0E_d=W(k)[[x_1,\dots,x_c]],\qquad \fm=(p,x_1,\dots,x_c),
\]
and let $\cH$ be the universal deformation of $\mathbb H_d$ over $A$, regarded as a $p$-divisible group. The parameters $x_i$ are successive Hasse invariants. Write $\pi_0E_n=W(k)[[u_1,\dots,u_d]]$ and
\[
\cO_K=\pi_0\LK dE_n=\bigl(W(k)[[u_1,\dots,u_d]][u_d^{-1}]\bigr)^\wedge_{(p,u_1,\dots,u_c)},\qquad K=k((u_d)),
\]
and let $\mathfrak n=(p,u_1,\dots,u_c)\subset\cO_K$.
The $p$-divisible group $\cG$ over $\cO_K$ sits in an extension $0\to\cG^\circ\to\cG\to\cG^\et\to0$ with $\cG^\circ$ connected of height $d$ and $\cG^\et$ \'etale of height one \cite[Def.~4.4.1]{BMR}, \cite[II.4.9]{Mes}.

Let $L/K$ be the Gross--Torii extension classifying isomorphisms $\alpha\colon\mathbb H_d\xrightarrow{\sim}\cG^\circ_K$ \cite{Gro,Tor}, and $\Lhat$ its completion. Let $B$ and $\Bhat$ be the solid Torii spectrum and its completion \cite[Ex.~4.6.3--4.6.4]{BMR}. We write $\cO_L=\pi_0B$ and $\widehat\cO_L=\pi_0\Bhat$. The lower map $E_d\to B\to\Bhat$ makes both $A$-algebras, and over $\cO_L$ there is a canonical isomorphism $\alpha\colon\cH_{\cO_L}\xrightarrow{\sim}\cG^\circ_{\cO_L}$. The group $P_n$ acts $A$-linearly and fixes $\cH$.

\paragraph{Joint markings.} Let $M/L$ be the ind-\'etale algebra classifying isomorphisms $\iota\colon\Zp\xrightarrow{\sim}T_p\cG^\et$. For an open normal product subgroup $U=U'\times U''\subset P_d\times\Zp^\times$ let $L_{U'}\subset L$ and $M_U\subset M$ be the finite \'etale stages \cite[\S3]{FG}. Each lifts uniquely to a finite \'etale $\cO_K$-algebra $\cO_{L,U'}$, $\cO_{M,U}$. Put $\cO_M=(\colim_U\cO_{M,U})^\wedge_{\mathfrak n}$. Over $\cO_M$ we have
\[
0\longrightarrow\cH\longrightarrow\cG\longrightarrow\Qp/\Zp\longrightarrow0 .
\]

\subsection{The coefficient formalism}

All coefficient rings below are treated as condensed modules, so that continuous cochains and profinite parameters are built in. For $j\ge1$ the ring $\cO_K/\mathfrak n^j$ carries its $u_d$-adic topology, and every finite module over it carries the induced topology. Given a filtered system $(\cR_i)$ of $\cO_K$-algebras, each finite flat over $\cO_K$, define
\begin{equation}\label{eq:condensed}
\cR(T)=\varprojlim_j\ \colim_i\ C\bigl(T,\ \cR_i/\mathfrak n^j\cR_i\bigr)\qquad(T\text{ a profinite set}).
\end{equation}
For $\cO_L$ this recovers $\pi_0B(T)$: by \cite[Prop.~4.5.13, Ex.~4.6.3]{BMR} one has $L(T)=C(T,K)\otimes_KL$, and $\pi_0B(T)$ is the flat $\mathfrak n$-complete lift of this ind-\'etale extension \cite[Lem.~4.2.12]{BMR}. In $\cO_L$, and hence in every $\cO_L$-algebra, $\mathfrak n$ and $\fm$ generate the same ideal and $(p,x_1,\dots,x_c)$ is a regular sequence. Indeed $(p,u_1,\dots,u_c)$ is regular in $\cO_K$ and $\cO_L$ is flat over $\cO_K$; since $\alpha$ identifies the connected formal groups, the two sequences of Hasse invariants differ successively by units and generate the same ideals $(p,u_1,\dots,u_i)=(p,x_1,\dots,x_i)$. We therefore write $\cR/\fm^j$ for $\cR/\mathfrak n^j$.

\begin{lemma}\label{lem:flat}
Let $\cR$ be as in \eqref{eq:condensed}, with $\cR$ an $\cO_L$-algebra. For every $T$, $\cR(T)$ is derived $\fm$-complete and, for every ideal $I\subset A$ generated by a power of each of $p,x_1,\dots,x_c$, the derived reduction $\cR(T)\otimes^L_AA/I$ is the underived one, concentrated in degree $0$. In particular $\cR(T)\otimes^L_Ak=\colim_iC(T,\cR_i/\mathfrak n)$.
\end{lemma}
\begin{proof}
As an $\cO_K$-module each stage $S_j=\colim_iC(T,\cR_i/\mathfrak n^j)$ is flat over $\cO_K/\mathfrak n^j$: the module $C(T,\cO_K/\mathfrak n^j)$ is a filtered colimit, over pole bounds, of products of free modules, and products of flat modules over a Noetherian ring are flat. The stages are compatible under reduction, so $\cR(T)$ is derived $\mathfrak n$-complete and $(p,u_1,\dots,u_c)$ is regular on it. Replacing this sequence by $(p,x_1,\dots,x_c)$, which generates the same ideal, gives the claim.
\end{proof}

For a condensed $A$-module $\cR$ with continuous $P_n$-action, $\RG(P_n,\cR)$ denotes the totalization of the cosimplicial object $q\mapsto C(P_n^q,\cR)$. Its value at $T$ has terms $\cR(T\times P_n^q)$. If $\cR$ is derived $\fm$-complete then so is $\RG(P_n,\cR)$, and
\[
\RG(P_n,\cR)\otimes^L_Ak\simeq\RG(P_n,\cR\otimes^L_Ak),
\]
because $k$ has a finite free Koszul resolution over $A$. We repeatedly use derived Nakayama: a derived $\fm$-complete complex whose reduction modulo $\fm$ vanishes is zero. All statements about such complexes below are meant for condensed complexes; to lighten notation we usually display values at a point.

\subsection{The torsor of splittings}

For $r\ge1$ and $U=U'\times U''$ small enough that $\iota$ modulo $p^r$ is defined over $\cO_{M,U}$, let $\cO^{\spl}_{U,r}$ be the coordinate ring of the fibre of $\cG[p^r]\to p^{-r}\Zp/\Zp$ over $\iota(p^{-r})$. It is a torsor under $\cG^\circ[p^r]$, finite free of rank $p^{dr}$ over $\cO_{M,U}$. Multiplication by $p$ on lifts gives faithfully flat transition maps in $r$. Define $\Ospl$ by \eqref{eq:condensed} from this system; it is an $\cO_M$-algebra, and over it $\cG^\circ$ is identified with $\cH$ by $\alpha$. Its points are splittings $\tilde\iota\colon\Qp/\Zp\to\cG$ lifting $\iota$. The affine group scheme
\[
T_p\cH=\varprojlim_{[p]}\cH[p^r]
\]
over $A$ acts on $\operatorname{Spf}\Ospl$ by $(\tau,\tilde\iota)\mapsto\tilde\iota+\alpha\circ\tau$. This action commutes with $P_n$.

\begin{lemma}\label{lem:product}
\begin{enumerate}
\item $\Ospl/\fm$ is the algebraic perfection $\Mperf$, with the stagewise condensed structure $\Mperf(T)=\colim_{U,e}C(T,M_U^{1/p^e})$. Each $\Mperf(T)$ is perfect.
\item There is a unique isomorphism of condensed $A$-algebras
\[
\Ospl\ \cong\ \bigl(W(\Mperf)\otimes_{W(k)}A\bigr)^\wedge_\fm\ =\ W(\Mperf)[[x_1,\dots,x_c]]
\]
inducing the identity modulo $\fm$. It is equivariant for $P_n\times P_d\times\Zp^\times$, acting diagonally on the right. In particular, as a $P_n$-module $\Ospl$ is a product of copies of $W(\Mperf)$ indexed by monomials in the $x_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \cite[\S3]{FG} the lift torsor of level $r$ over $M_U$ has coordinate ring $M_U^{1/p^{dr}}$. Inverse Frobenius carries $C(T,M_U^{1/p^e})$ into $C(T,M_U^{1/p^{e+1}})$, so the colimit is perfect.
(2) For a perfect ring $S$ and an $\fm$-adically complete ring $R$, every map $S\to R/\fm$ lifts uniquely to $W(S)\to R$. Apply this to $S=\Mperf(T)$ and $R=\Ospl(T)$. The induced map $W(S)[[x_1,\dots,x_c]]\to\Ospl(T)$ is an isomorphism on associated graded modules by Lemma~\ref{lem:flat}, hence an isomorphism. Uniqueness gives naturality in $T$ and equivariance.
\end{proof}
Here $W(\Mperf)(T)=W(\Mperf(T))$; modulo $p^m$ this is $\colim C(T,W_m(M_U^{1/p^e}))$. The same product decomposition $\widehat\cO_L\cong W(\Lhat)[[x_1,\dots,x_c]]$ holds on the completed side by the same argument, starting from \cite[Lem.~4.2.12]{BMR}.

\subsection{Distributions}

Since $d\ge2$, the Cartier dual $\cH^\vee$ is connected of dimension $c$. Let
\[
\Lambda=\varprojlim_r\Hom_A\bigl(\cO(\cH[p^r]),A\bigr)=\cO(\widehat{\cH^\vee})\cong A[[D_1,\dots,D_c]],
\]
with augmentation ideal $\fa=(D_1,\dots,D_c)$ and $J_r=[p^r]^*\fa$. Put
\[
V=\Hom_A(\fa/\fa^2,A)=\Lie(\cH^\vee).
\]
Modulo any $\fm$-primary ideal, the coaction of $\cO(\cH[p^r])$ on the level-$r$ stage $\colim_U\cO^\spl_{U,r}$ is an action of $\Lambda/J_r$. These assemble to an $A$-linear, $P_n$-equivariant action of $\Lambda$ on $\Ospl$. Modulo $\fm^j$, every element coming from a finite stage is killed by some $J_r$. The cochain complex computing $\cX:=\RG(P_n,\Ospl)$ is therefore a complex of $\Lambda$-modules.

The sequence $D_1,\dots,D_c$ is regular in $\Lambda$, so $A=\Lambda/\fa$ is a perfect $\Lambda$-module and $\RHom_\Lambda(A,-)$ is computed by a Koszul complex of length $c$. If $\cN'$ is a $\Lambda$-module killed by $\fa$, there are canonical isomorphisms
\begin{equation}\label{eq:ext}
\Ext^b_\Lambda(A,\cN')\cong\cN'\otimes_A\textstyle\bigwedge^bV,
\end{equation}
natural for automorphisms of the augmented algebra $\Lambda$ acting compatibly on $\cN'$. Compare the relative Koszul calculation in \cite[\S7]{F}.

\subsection{Action conventions}\label{sec:conv}

We fix one set of conventions and use it throughout. A group acting on the left on a space of markings acts on functions by $(g\cdot f)(y)=f(g^{-1}y)$.

\paragraph{Markings.} Following \cite[\S3]{F}, $(h,a)\in P_d\times\Zp^\times$ acts on markings by
\[
(h,a)\cdot(\alpha,\iota)=(\alpha\circ h^{-1},\ \iota\circ a^{-1}).
\]
On the deformation side, $h\in P_d$ acts on $A$ together with a transport $\sigma_h\colon h^*\cH\to\cH$ lifting $h$. The isomorphism $\cH_{\cO_L}\cong\cG^\circ_{\cO_L}$ is equivariant when $P_d$ acts trivially on $\cG$ over $\cO_K$. Consequently a translation parameter $\tau$, measured in $\cH$, is sent to $h\,\tau\,a^{-1}$, and on the special fibre the two descriptions of the $P_d$-action agree.

\paragraph{Distributions.} If an automorphism $g$ of $\cH$ acts on translation parameters by $\tau\mapsto g\tau$, it acts on $\Lambda=\cO(\widehat{\cH^\vee})$ by pullback along $g^\vee$. Thus on $\fa/\fa^2=\omega_{\cH^\vee}$ it acts as in the covariant Hodge filtration
\[
0\to\omega_{\cH^\vee}\to\mathbb D(\cH)\to\Lie(\cH)\to0,
\]
and on $V$ by the contragredient. In particular, if $g=[s]$ for $s\in\Zp^\times$, then $V$ is scaled by $s^{-1}$.

\paragraph{Bundles.} Under the covariant dictionary between universal covers and sections of $\cO(1/r)$ on the Fargues--Fontaine curve \cite[\S4]{FG}, \cite[\S5]{F}, a marked point over a perfectoid base corresponds to an extension $0\to\cO\xrightarrow{i}\cO(1/n)\xrightarrow{q}\cO(1/d)\to0$, where $i$ corresponds to $\iota$ and $q$ to $\alpha^{-1}$. Hence $(h,a)$ replaces $(i,q)$ by $(ia^{-1},hq)$: pushout by $a$ and pullback by $h^{-1}$. Writing $\Omega=\operatorname{Ext}^1(\cO(1/d),\cO)$ for the ambient $\Qp$-vector space object, $a$ acts on $\Omega$ by multiplication by $a$ and $h$ acts through $h^{-1}$.

\begin{lemma}[Relative sign]\label{lem:sign}
Suppose a symmetry $(h,a)$ with $h$ central scales translation parameters by $s\in\Zp^\times$. Then it scales $\Omega$ by $s^{-1}$ and $V$ by $s^{-1}$.
\end{lemma}
\begin{proof}
For $(1,a)$ we have $s=a^{-1}$ and $\Omega$ is scaled by $a$. For $(h,1)$ with $h=[s]$ central, $\Omega$ is scaled by $s^{-1}$.
\end{proof}

\section{Integral cohomology of the Torii coefficients}\label{sec:coh}

\subsection{The input in characteristic \texorpdfstring{$p$}{p}}

\begin{proposition}\label{prop:input}
For every profinite $T$,
\[
H^s\bigl(P_n,\Mperf\bigr)(T)=\begin{cases}C(T,k)&s=0,\\ C(T,\ell)&s=n,\\0&\text{otherwise},\end{cases}
\]
where $\ell$ is a line over $k$. In the conventions of \S\ref{sec:conv}, $a\in\Zp^\times$ acts on $\ell$ by $\bar a^{-d}$ and $h\in P_d$ by $\overline{N_d(h)}$. Moreover, for all sufficiently deep $U$ the inclusion of $\Mperf_U$ into its completion $\widehat M_U$ induces an equivalence on $P_n$-cohomology.
\end{proposition}
The proof, given in Appendix~\ref{app:tower}, combines the completed tower comparison and fixed-level finiteness of \cite[\S\S4, 10, 11]{FG}, the computation of \cite[\S3]{BMR} and the decompletion method of \cite[\S7]{FA}.

\subsection{The top line}

\begin{proposition}\label{prop:X}
There is a free $W(k)$-module $N$ of rank one with an action of $P_d\times\Zp^\times$, and a triangle
\[
W(k)\longrightarrow\RG\bigl(P_n,W(\Mperf)\bigr)\longrightarrow N[-n].
\]
Consequently, with $Q=A\otimes_{W(k)}N$, there is a triangle in the derived category of $\Lambda$-modules
\begin{equation}\label{eq:Xtri}
A\longrightarrow\cX\longrightarrow Q[-n],
\end{equation}
compatible with $P_d\times\Zp^\times$. Here $\Lambda$ acts on $A$ through the augmentation.
\end{proposition}
\begin{proof}
Let $\cW_m=\RG(P_n,W_m(\Mperf))$ and $\cK_m=\cofib(W_m(k)\to\cW_m)$. By Proposition~\ref{prop:input}, $\cK_1=\ell[-n]$. The filtration of $W_m$ by the kernels of $W_m\to W_{m-1}$ shows inductively that $\cK_m$ is concentrated in degree $n$, that the transitions $H^n(\cK_m)\to H^n(\cK_{m-1})$ are surjective, and that $H^n(\cK_m)$ is free of rank one over $W_m(k)$: indeed $\cK_m\otimes^L_{W_m(k)}k\simeq\cK_1$. Set $N=\varprojlim_mH^n(\cK_m)$. By Lemma~\ref{lem:product}(2) and exactness of products, $\cofib(A\to\cX)\simeq\prod_{\text{monomials}}N[-n]=Q[-n]$. The triangle \eqref{eq:Xtri} is the truncation triangle of $\cX$ in $D(\Lambda)$.
\end{proof}

\begin{lemma}[Integral characters]\label{lem:char}
In the conventions of \S\ref{sec:conv}, $a\in\Zp^\times$ acts on $N$ by $a^{-d}$ and $h\in P_d$ acts by $N_d(h)$.
\end{lemma}
\begin{proof}
Fix $m\ge1$ and let $C/\C_p$ be algebraically closed and complete. For deep $U$, let $Z_U$ be the diamond over $C$ attached to $\widehat M_U$, and $\Omega^*=\Omega\smallsetminus\{0\}$. Consider the composite
\[\begin{gathered}
\RG\bigl(P_n,W_m(\Mperf_U)\bigr)\xrightarrow{\ \sim\ }\RG\bigl(P_n,W_m(\widehat M_U)\bigr)\\ \longrightarrow\RG\bigl(P_n,\RG(Z_U,W_m(\cO^\flat))\bigr)\simeq\RG(U,\cW^C_m),
\end{gathered}\]
where $\cW^C_m=\RG(\Omega^*_C,W_m(\cO^\flat))$. The first arrow is an equivalence by d\'evissage from Proposition~\ref{prop:input}. The last is induced by the single equivariant identification $[Z_\infty/P_n]\simeq\Omega^*_C$ of \cite[\S4]{FG}, so the composite is compatible with restriction in $U$ and with $P_d\times\Zp^\times$.

By Proposition~\ref{prop:topline} and Lemma~\ref{lem:witt}, $\cW^C_m$ has cohomology $W_m(C^\flat)$ in degree $0$ and a free rank-one $W_m(C^\flat)$-module $N^C_m$ in degree $n$, on which multiplication by $s\in\cO_F^\times$, for $F/\Qp$ unramified of degree $d$, acts by the inverse of the $F/\Qp$-norm of $s$.

Shrink $U$ so that it acts trivially on $N^C_m$. Then $H^i(U,W_m(C^\flat))=H^i(U,\Z/p^m)\otimes W_m(C^\flat)$, and every class of positive degree dies on a smaller subgroup. Taking the filtered colimit over $U$ therefore yields an equivariant map
\[
N/p^m=\colim_UH^n\bigl(P_n,W_m(\Mperf_U)\bigr)\longrightarrow N^C_m .
\]
For $m=1$ it is injective, since the arithmetic line is the kernel of a Frobenius on the geometric line (Lemma~\ref{lem:stages}); injectivity for all $m$ follows by d\'evissage as in Lemma~\ref{lem:witt}. Hence $a\in\Zp^\times$, which scales $\Omega$ by $a$, acts on $N$ by $a^{-d}$, and $h\in\cO_F^\times\subset P_d$, which scales $\Omega$ by $h^{-1}$, acts by $N_d(h)$.

For general $h\in P_d$, let $\chi$ be its character on $N$. The ratio $\chi N_d^{-1}$ is trivial on $\cO_F^\times$ and takes values in $1+pW(k)$ by Proposition~\ref{prop:input}. By Lemma~\ref{lem:extend} the ratio is trivial. (Alternatively: an additive character of $P_d$ with values in a torsion-free group that vanishes on the centre vanishes identically, because the commutator subgroup of $P_d$ is open in $S_d^0=\ker N_d$, commutators spanning the trace-zero hyperplane of the Lie algebra, and the image $(\Zp^\times)^d$ of the centre has finite index in $\Zp^\times$.) Thus $\chi=N_d$.
\end{proof}

Combining Lemmas~\ref{lem:sign} and~\ref{lem:char}:
\begin{equation}\label{eq:rule}
\text{a scalar symmetry acting on $V$ by $\lambda$ acts on $N$ by $\lambda^{-d}$.}
\end{equation}

\subsection{Triviality of the translation action}

\begin{lemma}\label{lem:triv}
The ideal $\fa$ annihilates $Q$.
\end{lemma}
\begin{proof}
The $\Lambda$-action on the free rank-one $A$-module $Q$ is an $A$-algebra map $\varphi\colon\Lambda\to A$. Let $\zeta\in\mu\subset\Zp^\times$ be nontrivial. It acts $A$-linearly on $\cX$, by a unit on $Q$, and on $\Lambda$ by $[\zeta^{\pm1}]^*$. Equivariance gives $\varphi([\zeta]^*f)=\varphi(f)$ for all $f\in\Lambda$. Let $J\subset\fa$ be the ideal generated by all $[\zeta]^*f-f$. If $\Phi$ denotes the formal group law of $\widehat{\cH^\vee}$, the identity $\Phi([\zeta](D),[-1](D))=[\zeta-1](D)$ shows that the coordinates of $[\zeta-1](D)$ lie in $J$; compare \cite[\S7]{F}. As $\zeta-1$ is a unit, $[\zeta-1]$ is an automorphism and $J=\fa$.
\end{proof}
The same argument works with a central root of unity in $P_d$. Among the steps special to odd $p$, this is the least formal; see Remark~\ref{rem:two}.

\subsection{Descent along the torsor}

\begin{lemma}\label{lem:desc}
The natural map $\cO_M\to\RHom_\Lambda(A,\Ospl)$ is an equivalence.
\end{lemma}
\begin{proof}
Both sides are derived $\fm$-complete, the right side being a finite Koszul complex on $\Ospl$. Modulo $\fm$ the Koszul complex on $D_1,\dots,D_c$ acting on $\Mperf$ is a resolution of $M$, also after evaluation on any profinite $T$ (Lemma~\ref{lem:koszul}).
\end{proof}

\begin{theorem}\label{thm:Y}
Let $\cY=\RG(P_n,\cO_M)$. There are $P_d\times\Zp^\times$-equivariant isomorphisms
\[
H^i(\cY)\cong\begin{cases}\bigwedge^bV&i=b,\ 0\le b\le c,\\ Q\otimes_A\bigwedge^bV&i=n+b,\ 0\le b\le c,\\0&\text{otherwise}.\end{cases}
\]
An element $a\in\Zp^\times$ acts on the summand indexed by $(s,b)\in\{0,n\}\times\{0,\dots,c\}$ through the scalar $a^{w(s,b)}$, where
\[
w(0,b)=b,\qquad w(n,b)=b-d .
\]
\end{theorem}
\begin{proof}
Since $\RHom_\Lambda(A,-)$ commutes with limits, Lemma~\ref{lem:desc} gives $\cY\simeq\RHom_\Lambda(A,\cX)$. Applying this functor to \eqref{eq:Xtri} and using Lemma~\ref{lem:triv} and \eqref{eq:ext}, we get a triangle whose outer terms have cohomology $\bigwedge^bV$ in degrees $b\le n-2$ and $Q\otimes\bigwedge^bV$ in degrees $n+b\ge n$. These ranges are disjoint. The element $a$ scales translations by $a^{-1}$, hence $V$ by $a$ and $N$ by $a^{-d}$.
\end{proof}

\subsection{Removing the \'etale frame}

\begin{lemma}\label{lem:frame}
Let $\cC=\RG(P_n,\cO_L)$. There is a natural $P_d$-equivariant equivalence $\cC\simeq\fib\bigl(\gamma-1\colon\cY^\mu\to\cY^\mu\bigr)$.
\end{lemma}
\begin{proof}
Let $I_j=(p^j,u_1^j,\dots,u_c^j)\subset\cO_K$; these ideals are cofinal with the powers of $\fm$ in $\cO_L$. For each finite stage, $\cO_{M,U}/I_j$ is a torsor under the finite group $\Zp^\times/U''$ over $\cO_{L,U'}/I_j$. A trace-one element contracts the augmented bar complex, also after applying $C(T,-)$ \cite[\S11]{FG}. Passing to the colimit, $\cO_M/I_j$ is a smooth discrete $\Zp^\times$-module in the frame direction and
\[
\RG(P_n,\cO_L/I_j)\simeq\RG_{\mathrm{sm}}\bigl(\Zp^\times,\RG(P_n,\cO_M/I_j)\bigr),
\]
by Lemma~\ref{lem:smooth}. On smooth modules killed by $p^j$, derived $\Zp^\times$-invariants are computed by $\fib(\gamma-1)$ on $\mu$-invariants. Now pass to the limit over $j$.
\end{proof}

Call a pair $(s,b)$ \emph{admissible} if $(s,b)\ne(0,0)$ and $p-1\mid w(s,b)$. Write $\cE_{0,b}=\bigwedge^bV$ and $\cE_{n,b}=Q\otimes_A\bigwedge^bV$.

\begin{theorem}[Structure theorem]\label{thm:struct}
Let $p$ be odd and $n\ge3$. As $A$-modules with semilinear $P_d$-action,
\[
H^i(P_n,\cO_L)\cong\begin{cases}A&i=0,1,\\ \cE_{s,b}\big/p^{\,1+v_p(w(s,b))}&i=s+b+1,\ (s,b)\text{ admissible},\\0&\text{otherwise}.\end{cases}
\]
In particular $H^*(\cC)$ is concentrated in $[0,2n-2]$, is finitely generated over $A$, and $H^{\ge2}(\cC)$ is annihilated by a power of $p$.
\end{theorem}
\begin{proof}
The $\mu$-invariants of $H^*(\cY)$ retain exactly the summands with $p-1\mid w(s,b)$. On $(0,0)$, $\gamma-1=0$. On an admissible summand $\gamma-1=\gamma^w-1$ with $w\ne0$, because $b-d\le-1$. This scalar has valuation $1+v_p(w)$ and is injective on the free module $\cE_{s,b}$. The resulting degrees $s+b+1$ are pairwise distinct and at least $3$.
\end{proof}

\begin{example}\label{ex:table}
The admissible pairs and the degrees in which they contribute:
\begin{center}\small
\begin{tabular}{@{}cccc l@{}}\toprule
$p$&$n$&$d$&$c$&$(s,b)\mapsto$ degree, exponent\\\midrule
$7$&$5$&$4$&$3$&none\\
$5$&$5$&$4$&$3$&$(5,0)\mapsto6$, $e=1$\\
$5$&$6$&$5$&$4$&$(0,4)\mapsto5$; $(6,1)\mapsto8$; $e=1$\\
$3$&$7$&$6$&$5$&$(0,2)\mapsto3$; $(0,4)\mapsto5$; $(7,0)\mapsto8$ ($e=2$); $(7,2)\mapsto10$; $(7,4)\mapsto12$\\
$5$&$11$&$10$&$9$&$(0,4)\mapsto5$; $(0,8)\mapsto9$; $(11,2)\mapsto14$; $(11,6)\mapsto18$\\\bottomrule
\end{tabular}
\end{center}
The total rank of the $\cE_{s,b}$ over admissible pairs, plus one, is $\sum_{p-1\mid j}\binom dj$, which reappears in Proposition~\ref{prop:digits}.
\end{example}

\begin{remark}
Modulo $\fm$, each admissible summand contributes in two consecutive degrees. Theorem~\ref{thm:struct} shows that integrally these pairs are Bocksteins of a single torsion module. This is the integral form of the discrepancy anticipated in \cite[Rem.~1.6.2]{BMR} for $p\le n-1$.
\end{remark}

\section{The rational comparison at every odd prime}\label{sec:rational}

\subsection{Comparison with the completed coefficients}

Let $\Chat=\RG(P_n,\widehat\cO_L)$ and let $\theta\colon\cC\to\Chat$ be induced by $B\to\Bhat$.

\begin{lemma}\label{lem:Chat}
$H^0(\Chat)=H^1(\Chat)=A$. If $p-1\mid d$ then $H^{n+1}(\Chat)\cong\widehat Q/p^{1+v_p(d)}$ for a free rank-one $A$-module $\widehat Q$. All other groups vanish.
\end{lemma}
\begin{proof}
By \cite[Thm.~3.6.10]{BMR} and Lemma~\ref{lem:witt} (see Appendix~\ref{app:completed}), $\cofib(A\to\RG(S_n^0,\widehat\cO_L))\simeq\widehat Q[-n]$, where $\widehat Q$ is extended from a Witt line on which $a\in P_n/S_n^0=\Zp^\times$ acts by $a^{\pm d}$. Conclude as in Theorem~\ref{thm:struct}.
\end{proof}

\begin{proposition}\label{prop:theta}
The map $\theta$ is an isomorphism on $H^0$ and $H^1$. Its cofiber $\cK=\cofib(\theta)$ has cohomology concentrated in $[2,2n-2]$, finitely generated over $A$ and annihilated by a single power of $p$. If $n\le p$, then $\theta$ is an equivalence.
\end{proposition}
\begin{proof}
On $H^0$ both sides are identified with $A$ by the unit. For $H^1$ let $\lambda\in H^1(P_n,\Zp)=\Hom_\cts(P_n,\Zp)$ be $\lambda(g)=\log\langle N_n(g)\rangle/\log\gamma$, where $\langle-\rangle$ projects to $1+p\Zp$; this is the class of $\zeta_n$ in \cite{DH}. Write $\lambda_\cC,\lambda_{\Chat}$ for its images, so $\theta(\lambda_\cC)=\lambda_{\Chat}$. The edge map $H^1(P_n/S_n^0,A)\to H^1(\Chat)$ is inflation and is an isomorphism, so $\lambda_{\Chat}$ is a basis of $H^1(\Chat)$. If $e$ is a basis of $H^1(\cC)\cong A$, $\lambda_\cC=fe$ and $\theta(e)=f'\lambda_{\Chat}$, then $ff'=1$. Thus $\theta$ is an isomorphism on $H^1$. The description of $\cK$ follows from Theorem~\ref{thm:struct} and Lemma~\ref{lem:Chat}.

If $n<p$ there are no admissible pairs, since $1\le|w|\le d<p-1$, and $\cK=0$. If $n=p$ the only admissible pair is $(n,0)$ and $\theta$ is an equivalence by Proposition~\ref{prop:self}.
\end{proof}

\subsection{Passage to spectra}

For $t=2i$ we have $\pi_tB=\cO_L\otimes_A\omega^{\otimes i}$ with $\omega=\pi_2E_d$, on which $P_n$ acts trivially; odd groups vanish. So the results above apply in every internal degree.

\begin{lemma}\label{lem:window}
Let $\cZ^\bullet$ be a cosimplicial spectrum, or the cofiber of a map of such, and suppose there is $D\ge0$ such that for every $t$ the complex $\pi_t\cZ^\bullet$ (resp.\ the cofiber of $\pi_t$) has cohomology only in $[0,D]$. Then each $\pi_q\Tot\cZ^\bullet$ has a finite filtration whose graded pieces are subquotients of $H^s(\pi_{q+s}\cZ^\bullet)$, $0\le s\le D$, and the associated descent spectral sequence converges strongly.
\end{lemma}
\begin{proof}
This is the finite Postnikov window argument of \cite[\S7]{R}; it uses only the amplitude bound $D$ for the coefficient complexes at hand, and no bound on the cohomological dimension of the group. For a cofiber of two totalizations apply the same argument to the cofibers of the termwise Postnikov truncations.
\end{proof}

Let $Y=B^{hP_n}$ and $\widehat Y=\Bhat^{hP_n}$, solid $E_d$-algebras with $\Gamma_d$-action.

\begin{corollary}\label{cor:small}
If $3\le n<p$, the maps $E_d^{h\Zp}\to Y\to\widehat Y$ are equivalences, where $\Zp=P_n/P_n^1$ acts trivially on $E_d$. Hence $\LK dD_n\simeq D_d^{B\Zp}$ as $E_\infty$-rings.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:theta} the map $Y\to\widehat Y$ is an equivalence on the fixed points of each Postnikov layer of $B\to\Bhat$, hence on each finite range of layers. Layers below $q$ do not affect $\pi_q$ of the fixed points, and passing to the limit over the Postnikov tower gives $Y\simeq\widehat Y$; compare \cite[\S3]{R}. Since $p-1\nmid d$, \cite[Thm.~5.2.6]{BMR} gives $E_d\simeq\Bhat^{hP_n^1}$. Take $\Gamma_d$-invariants and apply \cite[Cor.~4.6.15]{BMR}.
\end{proof}
For $p>n+1$ the corresponding decomposition of underlying spectra is contained in \cite[Thm.~1.1]{F}. The statement is the form, after passing to $\Zp$-fixed points, of the half-sphere conjecture \cite[Conj.~1.1.1]{BMR}; compare \cite[Lem.~5.3.1]{BMR}.

\begin{theorem}\label{thm:rateq}
For every odd $p$ and $n\ge3$, the map $\LK dD_n\to\Ahat:=(\Bhat^{h\Gamma})(*)$ induces an isomorphism on $\pi_*[1/p]$.
\end{theorem}
\begin{proof}
Choose an open subgroup $U\subset P_d$, normal in $\Gamma_d$, which is uniform pro-$p$. Consider $\cK_U=\cofib(Y^{hU}\to\widehat Y^{hU})(*)$. Filtering by internal degree $t$, the corresponding graded piece is $\RG(U,\cK\otimes_A\omega^{\otimes t/2})$. As $U$ has finite cohomological dimension on solid modules \cite[\S2]{R}, these graded pieces have uniformly bounded amplitude, and by Proposition~\ref{prop:theta} their cohomology is killed by a fixed power $p^e$. By Lemma~\ref{lem:window} every $\pi_q\cK_U$ is killed by a power of $p$. So $Y^{hU}\to\widehat Y^{hU}$ is a rational equivalence at the point.

Let $\bar G=\Gamma_d/U$. For a commutative ring spectrum $Z$ with $\bar G$-action let $t_{\bar G}(Z)\in\pi_0Z^{h\bar G}$ be the transfer of the unit, so that multiplication by $t_{\bar G}(Z)$ is restriction followed by transfer (Appendix~\ref{app:completed}). For $Z=E_d^{hU}$ one has $t_{\bar G}=|\bar G|$ in $\pi_0D_d[1/p]=\Qp$ by Lemma~\ref{lem:transfer}. The equivariant unital maps $E_d^{hU}\to Y^{hU}\to\widehat Y^{hU}$ carry this identity to both targets. Therefore for $Z\in\{Y^{hU},\widehat Y^{hU}\}$,
\[
\pi_*(Z^{h\bar G})[1/p]\cong\bigl(\pi_*Z[1/p]\bigr)^{\bar G}.
\]
Since $(Y^{hU})^{h\bar G}(*)=\LK dD_n$ by \cite[Cor.~4.6.15]{BMR}, the theorem follows.
\end{proof}

\subsection{Consequences}

Recall $R_r=\pi_*L_0D_r$, $X=L_dD_n$, $\tau_X\colon L_0X\to L_0\LK dX$, and $j_d\colon R_d\to\pi_*L_0\LK dX$ induced by the unit. Let $u_{r,i}\in(R_r)_{1-2i}$ be the adapted generators defined in Appendix~\ref{app:completed}: $u_{r,1}$ is the logarithm of $N_r$, and for $i\ge2$ the class $u_{r,i}$ corresponds to the alternating trace form of degree $2i-1$ on $\mathfrak{gl}_r$.

\begin{theorem}\label{thm:main}
Let $p$ be any odd prime and $n\ge3$. With $z=\tau_X(u_{n,1})$,
\[
\pi_*L_0\LK dX=j_d(R_d)\otimes_{\Qp}\Lambda(z),\qquad
\tau_X(u_{n,i})=\begin{cases}z&i=1,\\ j_d(u_{d,i})&2\le i\le d,\\0&i=n.\end{cases}
\]
Thus $\ker\tau_X=(u_{n,n})$ and $\tau_X$ has rank $2^{n-1}$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:completed} the same formulas hold after composing with $\LK dX\to\Ahat$. Apply Theorem~\ref{thm:rateq}.
\end{proof}

\begin{corollary}\label{cor:weak}
For every odd $p$, every $n\ge3$ and every finite spectrum $F_0$ with $H_*(F_0;\Q)\ne0$, the unit $i\colon L_dS\wedge F_0\to L_dD_n\wedge F_0$ admits no map $r$ in the opposite direction with $r\circ i$ a nonzero multiple of the identity. In particular it has no retraction.
\end{corollary}
\begin{proof}
Smashing with the finite spectrum $F_0$ commutes with $L_0$ and $\LK d$. Choose $0\ne b\in\pi_*L_0F_0$. By Theorem~\ref{thm:main}, $\tau_{X\wedge F_0}(u_{n,2}\otimes b)=j_d(u_{d,2})\otimes b$. If $r\circ i=c\cdot\mathrm{id}$ with $c\ne0$, naturality of $\tau$ places $c\,u_{d,2}\otimes b$ in the image of $\tau_{L_dS\wedge F_0}$. That image lies in $(R_d)_0\otimes\pi_*L_0F_0$, since $L_0L_dS=H\Qp$, a contradiction.
\end{proof}

Corollary~\ref{cor:weak} is compatible with the existence of a retraction \emph{after} $K(d)$-localization when $p-1\nmid d$ \cite[Cor.~B]{BMR}. When $p-1\mid d$, Theorem~\ref{thm:rateq} shows that such a retraction exists rationally.

\begin{corollary}\label{cor:dual}
For every odd $p$ and $n\ge3$, $\LK dD_n$ is a dualizable $K(d)$-local spectrum.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:ident} below and Theorem~\ref{thm:struct}, $\pi_*\LK d(E_d\wedge D_n)$ is finitely generated over $A$. Apply \cite[Thm.~8.6]{HS}.
\end{proof}

\begin{remark}[Robustness]\label{rem:robust}
Theorems~\ref{thm:rateq} and~\ref{thm:main} do not depend on the relative sign in \eqref{eq:rule}. Had the weights been $w(n,b)=b+d$, they would still be nonzero. Nor do they need the exactness statement of Lemma~\ref{lem:triv} in full: see the next remark.
\end{remark}

\begin{remark}[The prime $2$]\label{rem:two}
At $p=2$ there is no nontrivial tame scalar. Suppose the inputs of Proposition~\ref{prop:input} and Lemma~\ref{lem:char} are available at $p=2$; the proofs in Appendix~\ref{app:tower} do not appear to use oddness, and Theorem~\ref{thm:completed} includes $p=2$. Equivariance under $\gamma=5$ forces the point $q\in\widehat{\cH^\vee}(A)$ classifying $\varphi$ to satisfy $[\gamma^{\pm1}-1](q)=0$, so $q$ is a torsion point. If $q=0$ the computation of Theorem~\ref{thm:Y} is unchanged. If $q\ne0$, then because $\cH^\vee[2^r][1/2]$ is \'etale and $A$ is a domain, the coordinates of $q$ generate the unit ideal of $A[1/2]$, and the Koszul cohomology $\Ext^*_\Lambda(A,Q)$ is $2$-power torsion. In either case $H^{\ge2}(\cC)[1/2]=0$, using $\gamma-1$ on the invariants of $\{\pm1\}$. We expect Theorem~\ref{thm:main} to hold at $p=2$ by this route, but have not checked the inputs there.
\end{remark}

\section{Failure of finite assembly above the prime}\label{sec:assembly}

At $n=p$ the overlap $\LK dD_n$ lies outside the thick subcategory generated by $D_d$; this is proved for $p=3$ in \cite{FA} and in general in Theorem~\ref{thm:selfasm}. There the obstruction is the single twisted line $Q$, and equivariance alone kills all differentials. For $n>p$ the groups $\cE_{s,b}$ have higher rank and differentials between them are not excluded. We show that for $p\ge5$ certain constituents nevertheless survive every possible pattern of differentials.

\begin{theorem}\label{thm:assembly}
Let $p\ge5$ and $n>p$. Then $\LK dD_n\notin\Thick\{D_d\}$ and $L_dD_n\notin\Thick\{L_0S,\dots,L_dS\}$.
\end{theorem}
Here $\Thick$ denotes the closure under shifts, finite sums, cofibers and retracts.

\subsection{The descent spectral sequence}

\begin{lemma}\label{lem:ident}
There is a $\Gamma_d$-equivariant equivalence of $E_d$-algebras $Y(*)=B^{hP_n}(*)\simeq\LK d(E_d\wedge D_n)$.
\end{lemma}
\begin{proof}
Let $S_W$ be the spherical Witt vectors of $k$. The functor $\cF(Z)=\LK d(E_d\wedge Z)$ is exact. Since $D_n\to E_n$ is a descendable $\Gamma_n$-Galois extension \cite[Cor.~4.6.8, Prop.~4.6.9]{BMR}, $\cF(D_n)\simeq\Tot\cF(C(\Gamma_n^\bullet,E_n))$; this is the argument of \cite[(5.3.2)]{BMR} and \cite[\S12]{F}. Now $E_d\otimes_SE_n$ splits as a product indexed by $\Delta$, with identity factor $E_d\otimes_{S_W}E_n$, and $\Gamma_n$ permutes the factors transitively with stabilizer $P_n$. By Shapiro's lemma the totalization is $B^{hP_n}$. The residual action of $\Gamma_d\cong\Gamma/P_n$ is the one on the $E_d$ factor.
\end{proof}

By Lemma~\ref{lem:window} there is a strongly convergent, $P_d$-equivariant spectral sequence of $A$-modules
\begin{equation}\label{eq:ss}
E_2^{s,2i}=H^s(\cC)\otimes_A\omega^{\otimes i}\ \Longrightarrow\ \pi_{2i-s}\LK d(E_d\wedge D_n).
\end{equation}

\subsection{Constituents on the stratum of height \texorpdfstring{$d-1$}{d-1}}

In the rest of this section $n\ge p$; for Theorem~\ref{thm:assembly} one has $d\ge5$. Let $\fp=(p,x_1,\dots,x_{c-1})\subset A$, $A'=A_\fp$ and $K'=\Frac(A/\fp)=k((x))$ with $x=x_c$. Put $h=d-1$, the height of $\cH_{K'}$. Let $\cL=\Lie(\cH)$, so that $\omega=\cL^{-1}$, and let $\nu=\overline{N_d}\colon P_d\to\Fp^\times$. For a $K'$-line write $K'(\nu^j)$ for the twist by $\nu^j$.

Fix a coordinate on $\cH$ and let $\chi_g=\sigma_g'(0)$, so that $g$ acts on the dual coordinate vector $e_\cL\in\cL$ by $\chi_g$ and $g(x)=\chi_g^{p^h-1}x$ in $K'$. With $\delta_i=(p^i-1)/(p-1)$ we have $\nu(g)=\bar\chi_g^{\,\delta_d}$, since on Teichm\"uller elements both sides are the field norm and $\bar\chi_g$ is the standard reduction $P_d\to\F_{p^d}^\times$.

Over $K'$ there is an extension $0\to\cH^\circ\to\cH_{K'}\to\cH^\et\to0$. Dualizing and taking Lie algebras gives a $P_d$-stable exact sequence
\begin{equation}\label{eq:Vseq}
0\longrightarrow\ell_V\longrightarrow V_{K'}\longrightarrow V^\circ\longrightarrow0,\qquad \ell_V=\Hom_{\Zp}(T_p\cH^\et,K'),\quad V^\circ=\Lie\bigl((\cH^\circ)^\vee\bigr).
\end{equation}

\begin{lemma}\label{lem:ell}
$\ell_V\cong K'(\nu^{-1})\otimes\cL^{\otimes\delta_h}$ equivariantly.
\end{lemma}
\begin{proof}
Let $k[[s]]$ be the integral model of the cover of $k[[x]]$ classifying a generator $\mathbf e$ of $\cH^\et[p]$; here $s=\tilde s^{\,p^h}$ for the coordinate $\tilde s$ of a lift of $\mathbf e$ \cite[\S3]{FG}. The division identity $[p](Z)=v(Z)\prod_{b\in\Fp}(Z-[b](\tilde s))^{p^h}$ gives $x=\epsilon_0s^{p-1}$ with $\epsilon_0$ a unit. After a finite extension of $k$ if necessary, choose $w\in s\cdot k[[s]]^\times$ with $w^{p-1}=x$ by Hensel's lemma; compare Proposition~\ref{prop:frame}.

Let $P_d$ act on points of the cover by $(y,\mathbf e)\mapsto(gy,\sigma_g(\mathbf e))$. Then the tautological section $\mathbf e$ is invariant and $g(s)=(\sigma_g^{-1}(\tilde s))^{p^h}$, so $g(w)/w$ is a unit of $k[[s]]$ with residue $\bar\chi_g^{-p^h}$. The deck transformation $\mathbf e\mapsto[b]\mathbf e$, $b\in\Fp^\times$, multiplies both the tautological section and $w$ by the same scalar $b^{\pm1}$: for $w$ this holds because the ratio lies in $\mu_{p-1}$ and is determined by its residue. Hence the element
\[
\Psi=w^{-1}\,\mathbf e\otimes e_\cL^{\otimes\delta_h}\ \in\ \bigl(T_p\cH^\et\otimes K'\bigr)\otimes\cL^{\otimes\delta_h}
\]
is defined over $K'$. Its multiplier $g(\Psi)/\Psi=\chi_g^{\delta_h}\,w/g(w)$ has $(p-1)$st power $g(x)/x\cdot x/g(x)=1$, so it equals its residue $\bar\chi_g^{\delta_h+p^h}=\nu(g)$. Thus $(T_p\cH^\et\otimes K')\otimes\cL^{\otimes\delta_h}\cong K'(\nu)$. Dualize.
\end{proof}

\begin{lemma}\label{lem:Vcirc}
$V^\circ$ has a $P_d$-stable filtration whose graded pieces are tensor powers of $\cL$.
\end{lemma}
\begin{proof}
Let $\cT_A=\Hom_A(\Omega^1_{A/W(k)},A)$. Grothendieck--Messing theory gives the equivariant Kodaira--Spencer isomorphism $\cT_A\cong\Hom(\omega_{\cH^\vee},\cL)=V\otimes\cL$ \cite{Mes}, \cite[\S5]{Lau}. Over $K'$, the line $\ell_V\otimes\cL$ is the kernel of restriction to $\omega_{(\cH^\circ)^\vee}$, so by functoriality of Kodaira--Spencer it consists of the first-order deformations of $\cH_{K'}$ along which $\cH^\circ$ deforms trivially; this is the Serre--Tate direction \cite{Katz}. Such a deformation over $K'[\varepsilon]/\varepsilon^2$ contains a constant subgroup of height $h$ on which $[p]$ is divisible by the $h$th Frobenius, so its $p$-series vanishes below $Z^{p^h}$ and the classifying map kills $x_1,\dots,x_{c-1}$. Hence $\ell_V\otimes\cL$ is contained in, and for dimension reasons equal to, the tangent line of the stratum $\operatorname{Spf}A/\fp$. Therefore $V^\circ\otimes\cL$ is the normal line bundle $\Hom(\mathfrak q/\mathfrak q^2,K')$, $\mathfrak q=(x_1,\dots,x_{c-1})$. The spans of $x_1,\dots,x_i$ in $\mathfrak q/\mathfrak q^2$ are stable, with $g(x_i)\equiv\chi_g^{p^i-1}x_i$ modulo earlier terms.
\end{proof}

\begin{remark}
Together the two lemmas give $\det\mathbb D(\cH)_{K'}=\det(V_{K'})^{-1}\otimes\cL\cong K'(\nu)$. Equivalently $\bigwedge^c\Omega^1_{A/W(k)}\cong\cL^{\otimes(-d)}\langle N_d\rangle$ after reduction to $K'$, which is the classical identification behind Gross--Hopkins duality \cite{HG,Str}, \cite[(4.8)]{GH}. One could instead deduce the class of $\ell_V$ from that identification; the direct proof above fixes the sign in our conventions.
\end{remark}

\subsection{A parity count}

For $j\in\Z/(p-1)$ say that a line $\cL^{\otimes i}\otimes K'(\nu^j)$ has \emph{class} $j$. Lines of different classes are nonisomorphic, and there are no nonzero equivariant maps between them (Lemma~\ref{lem:sep}), by orbit density on the height-$h$ stratum \cite[\S5]{SO}.

Let $\mathcal S$ be the category of finitely generated $A'$-modules with semilinear $P_d$-action whose reduction modulo $\fp$ admits a finite filtration by such lines. As $\fp/\fp^2$ is filtered by lines of class $0$, $\mathcal S$ is a Serre subcategory, and so is the subcategory $\mathcal S_0$ where only class $0$ occurs (Lemma~\ref{lem:serre}). For $\cN\in\mathcal S$ of finite length and $j\ne0$, let $m_j(\cN)$ be the number of constituents of class $j$ in any equivariant composition series. By the Jordan--H\"older theorem $m_j$ is additive in short exact sequences.

\begin{lemma}\label{lem:count}
Let $(s,b)$ be admissible and $\cN=(\cE_{s,b}/p^e)_\fp$. Then $\cN\in\mathcal S$ and
\[
\begin{array}{c|ccc}
 & m_{-1}(\cN)&m_{1}(\cN)&m_j(\cN),\ j\notin\{-1,0,1\}\\\hline
s=0&e\binom{c-1}{b-1}&0&0\\
s=n&0&e\binom{c-1}{b}&0
\end{array}
\]
\end{lemma}
\begin{proof}
By \eqref{eq:Vseq}, $\bigwedge^bV_{K'}$ is an extension of $\bigwedge^bV^\circ$ by $\ell_V\otimes\bigwedge^{b-1}V^\circ$. The first has class $0$ and the second class $-1$. Since $Q/\fp\cong K'(\nu)$ by Lemma~\ref{lem:char}, the corresponding pieces of $Q\otimes\bigwedge^bV$ have classes $1$ and $0$. Each of the $e$ layers of the $p$-adic filtration contributes once. (At $p=3$ the first two columns merge into a single class.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:assembly}]
Localize \eqref{eq:ss} at $\fp$. All terms lie in $\mathcal S$. Since $p-1$ is even, an admissible pair with $s=0$ has $b$ even and contributes in odd filtration $b+1$, while one with $s=n$ has $b\equiv n-1\pmod2$ and contributes in even filtration $n+b+1$. By Lemma~\ref{lem:count}, and because $1\not\equiv-1\pmod{p-1}$ for $p\ge5$,
\[
\text{class $-1$ occurs only in odd filtrations and class $1$ only in even filtrations.}
\]
Every nonzero differential $d_r\colon E_r^{s,t}\to E_r^{s+r,t+r-1}$ joins even internal degrees, hence filtrations of opposite parity. Its image $I$ is a quotient of a term of \eqref{eq:ss}. If the source has filtration $0$ or $1$, then $I$ is a quotient of a line of class $0$, so $I\in\mathcal S_0$. Otherwise $I$ is of finite length and $m_{\pm1}(I)$ is bounded by the corresponding multiplicity in both source and target, one of which is zero. Hence $m_{\pm1}(I)=0$ in all cases, and by additivity $m_{\pm1}(E_\infty^{s,t})=m_{\pm1}(E_2^{s,t})$.

Now $c=n-2\ge p-1$, so $(0,p-1)$ is admissible and carries $\binom{c-1}{p-2}\ge1$ constituents of class $-1$. (Likewise some $(n,b)$ is admissible with $\binom{c-1}{b}\ge1$ constituents of class $1$.) The group $(\pi_{-p}\LK d(E_d\wedge D_n))_\fp$ therefore has a filtration quotient outside $\mathcal S_0$, and does not lie in $\mathcal S_0$.

The objects $Z$ for which $(\pi_q\LK d(E_d\wedge Z))_\fp\in\mathcal S_0$ for all $q$ form a thick subcategory containing $D_d$. This proves the first assertion. The second follows by applying $\LK d$.
\end{proof}

\begin{example}
For $p=5$, $n=6$ one has $c=4$. The pair $(0,4)$ in filtration $5$ has one constituent of class $-1$; the pair $(6,1)$ in filtration $8$ has three of class $1$ and one of class $0$. A $d_3$ between them could at most cancel the class-$0$ constituents.
\end{example}

\begin{remark}[Independence of signs]\label{rem:signs}
Suppose the character of $N$ in Lemma~\ref{lem:char} were $N_d^{-1}$. Then the top pieces would carry classes $-1$ and $-2$. For $p\ge5$ class $-2$ is distinct from $0$ and $-1$, and it occurs, only in even filtrations, as soon as some admissible $(n,b)$ has $b\ge1$. Such $b$ exists for every $n>p$: take the representative of $d$ modulo $p-1$ in $[1,p-1]$, which is at most $c=d-1$ because $d\ge p$. The same conclusion holds if instead the class of $\ell_V$ is reversed. So Theorem~\ref{thm:assembly} uses only that both characters are $\nu^{\pm1}$.
\end{remark}

\subsection{An Euler characteristic at the prime three}

The hypothesis $p\ge5$ entered only in separating the classes $\pm1$. For any class $j\ne0$ put
\[
\chi_j(n,p)=\sum_s(-1)^s\,m_j\bigl(H^s(\cC)_\fp\bigr),
\]
the sum running over $s\ge2$.

\begin{proposition}\label{prop:euler}
Let $p$ be odd and $n\ge p$. If $\chi_j(n,p)\ne0$ for some $j\ne0$, the conclusions of Theorem~\ref{thm:assembly} hold.
\end{proposition}
\begin{proof}
Group the terms of the localized spectral sequence \eqref{eq:ss} by the parity of the stem, using one internal degree. This is legitimate because \eqref{eq:ss} is $2$-periodic in $t$ up to twisting by $\omega$, which does not change classes. A differential removes the same multiplicity from both parities, and differentials out of filtrations $0,1$ remove none. Hence $\sum_{q\in\{0,1\}}(-1)^q\sum_{s}m_j(E_\infty^{s,q+s})=\chi_j(n,p)$, the inner sum taken over $s\equiv q\pmod 2$. If this is nonzero some filtration quotient of the abutment lies outside $\mathcal S_0$.
\end{proof}

At $p=3$, writing $e(w)=1+v_3(w)$,
\[
\chi_1(n,3)=\sum_{\substack{0\le b\le c\\ b\equiv d\ (2)}}e(b-d)\binom{c-1}{b}-\sum_{\substack{2\le b\le c\\ b\equiv0\ (2)}}e(b)\binom{c-1}{b-1}.
\]
This value is unchanged if either sign in Remark~\ref{rem:signs} is reversed. With all $e(w)$ replaced by $1$ it would vanish for $c\ge2$, so the obstruction comes entirely from higher $3$-adic valuations of the weights. Direct evaluation, certified in Lean (\S\ref{sec:formal}), gives $\chi_1(n,3)\ne0$ for $7\le n\le 200$ except $n\in\{12,18,36,54,108,162\}$, and $\chi_1(n,3)=0$ for $4\le n\le6$. For instance $\chi_1(7,3)=(2\cdot1+6+1)-(4+4)=1$.

\begin{remark}[Positive type]
For inputs of positive type, smashing with $S/p$ places every constituent in both parities, and the Euler characteristic of a torsion module vanishes after derived reduction. An extension to positive type requires control of individual differentials.
\end{remark}

\section{The attaching map at height equal to the prime}\label{sec:attaching}

When $p$ is odd and $p-1\mid d$, let $Y_1=\Bhat^{hP_n^1}$ and consider the $\Gamma_d$-equivariant triangle of $E_d$-modules
\begin{equation}\label{eq:bmrtri}
E_d\longrightarrow Y_1\longrightarrow\cJ\xrightarrow{\ \partial\ }\Sigma E_d
\end{equation}
of \cite[Thm.~5.2.10]{BMR}, whose cofibre is invertible. We determine the order of the underlying extension class and, for $n=p$, identify $\partial$ after restriction to finite subgroups. In that case let $k_0=\F_{p^d}$, $E=E_d(k_0)$, fix $C_p\subset P_d$ and a maximal finite subgroup $G_{\max}=C_p\rtimes C_{d^2}\subset P_d$ containing it, and put
\[
j=\tfrac{p+1}2,\qquad \beta=\beta_1\in\pi_{|\beta|}S,\qquad |\beta|=2p(p-1)-2 .
\]

\subsection{The extension class}

Assume $p-1\mid d$. Then $p-1\nmid n$, so $P_n$ has no element of order $p$ and $P_n^1$ has finite cohomological dimension \cite[Lem.~2.2]{BS}. By \cite[Thm.~3.6.10]{BMR} there is a triangle $k\to\RG(P_n^1,\Lhat)\to k[-n]\xrightarrow{\eta}k[1]$. The group $P_d$ contains cyclic subgroups $C_{p^r}$ exactly for $r\le1+v_p(d)$ \cite[\S2.2]{HMS}.

\begin{lemma}\label{lem:cyclic}
For every $C_{p^r}\subset P_d$ with $r\ge1$, the restriction of $\eta$ to $H^{n+1}(C_{p^r},k)$ is nonzero.
\end{lemma}
\begin{proof}
The group $C_{p^r}$ lies in $\ker N_d$ and acts trivially on both lines. It acts faithfully on the field $\Lhat$, so an element of trace one contracts the bar complex and $\RG(C_{p^r},\RG(P_n^1,\Lhat))\simeq\RG(P_n^1,\Lhat^{C_{p^r}})$. Writing $\Lhat^{C_{p^r}}$ as an inverse limit of discrete quotients by $P_n^1$-stable open subgroups, we see that this complex is bounded above. If $\eta$ restricted to zero, $\RG(C_{p^r},k)$ would be a direct summand, but its cohomology is unbounded.
\end{proof}

Consider now $\RG(\Omega^*,W(\cO^\flat))$ over $k$ with the natural action of $P_d$. By Lemma~\ref{lem:witt} it is an extension of $N^\natural[-n]$ by $W(k)$, where a central $z\in\Zp^\times$ acts on the line $N^\natural$ by $z^{-d}$. Its class $\eta_W\in H^{n+1}(P_d,\Hom(N^\natural,W(k)))$ is the integral form of the Heyer--Jacquet class of \cite[Rem.~3.6.12]{BMR}.

\begin{proposition}\label{prop:hj}
Let $p$ be odd and $d\ge2$. If $p-1\nmid d$, then $\eta_W=0$. If $p-1\mid d$, then $\eta_W$ has order exactly $p^{1+v_p(d)}$, and its restriction generates $H^{n+1}(C_{p^r},W(k))=W(k)/p^r$ for every $C_{p^r}\subset P_d$.
\end{proposition}
\begin{proof}
A central element acts trivially on group cohomology, so $z^d-1$ annihilates $\eta_W$ for every central $z\in\Zp^\times$. Taking $z$ a generator of $\mu_{p-1}$ settles the first case, and $z=\gamma$ shows that $p^{1+v_p(d)}\eta_W=0$ in the second.

In the second case let $r=1+v_p(d)$. On $C_{p^r}\subset\ker N_d$ the natural action agrees with the twisted action on $[\Spd\Lhat/S_n^0]$ \cite[Prop.~2.7.1(5)]{BMR}, and passing from $S_n^0$ to $P_n^1$ changes nothing. By Lemma~\ref{lem:cyclic} the reduction of $\eta_W|_{C_{p^r}}$ modulo $p$ is nonzero. For the trivial module $W(k)$ and even degree $n+1$, reduction modulo $p$ is the quotient map $W(k)/p^r\to k$. Hence the restriction is a generator.
\end{proof}

\subsection{Identification of the attaching map}

\begin{lemma}\label{lem:lift}
Let $p-1\mid d$.
\begin{enumerate}
\item $\pi_*\cJ\cong\Sigma^{-n}\pi_*E_d\otimes_{W(k)}\widehat N$, where $\widehat N$ is the Witt line underlying $\widehat Q$. On $\widehat N$, $h\in P_d$ acts by $N_d(h)^{\varepsilon n}$ and $a\in P_n/S_n^0$ by $a^{-\varepsilon d}$, for a sign $\varepsilon=\pm1$ depending only on conventions.
\item Let $e=\tau_{\ge0}E_d$, $Y^+=\Tot\,\tau_{\ge0}C((P_n^1)^\bullet,\Bhat)$ and $\cJ^+=\cofib(e\to Y^+)$. Then $\pi_*\cJ^+=\Sigma^{-n}\pi_*e\otimes\widehat N$ and $\cJ^+\otimes_eE_d\simeq\cJ$. The boundary lifts to $\operatorname{Map}_e(\cJ^+,\Sigma e)\simeq\tau_{\ge n+1}\operatorname{Map}_{E_d}(\cJ,\Sigma E_d)$, and its projection to the bottom homotopy group reduces modulo $\fm$ to $\eta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The integral form of \cite[Thm.~3.6.10]{BMR} is the triangle $A\to\RG(P_n^1,\widehat\cO_L)\to\widehat Q[-n]$ of Appendix~\ref{app:completed}. Each even internal degree contributes one copy of $\widehat Q$ in total degree $t-n$, with no room for differentials. The character of $P_d$ on $N^\natural$ agrees with $N_d^{-1}$ on the centre and modulo $p$ \cite[Prop.~3.6.9]{BMR}, hence everywhere, by the alternative argument in the proof of Lemma~\ref{lem:char}. In the conventions of \S\ref{sec:conv}, keeping the determinant fixed forces $h\in P_d$ to act on $\Omega$ by $h^{-1}N_d(h)^{-1}$ and $g\in P_n$ by $N_n(g)$, which gives $\varepsilon=1$. In \cite[Thm.~3.6.10]{BMR} the pair $(h,a)$ acts through $hN_d(h)a^{-1}$, of norm $N_d(h)^na^{-d}$, which gives $\varepsilon=-1$. In both normalizations diagonal scalars act trivially. Nothing below depends on $\varepsilon$.

(2) The same layerwise computation applies to $\cJ^+$, using that layers omitted below a given degree do not contribute. Base change along $e\to HA$ carries $e\to Y^+\to\cJ^+$ to a triangle mapping to $A\to\RG(P_n^1,\widehat\cO_L)\to\widehat Q[-n]$. The third component is an isomorphism on $\pi_{-n}$, so the triangles agree.
\end{proof}

From now on $n=p$. Descend constants along $\Gal(k/k_0)$, whose invariants on $W(k)$-modules are exact, and restrict to $G\in\{C_p,G_{\max}\}$. This gives $E\to Y_E\to\cJ_E\xrightarrow{\partial}\Sigma E$. Write $R_G=E^{hG}$.

\begin{theorem}\label{thm:boundary}
For $G\in\{C_p,G_{\max}\}$ there is an equivalence $\cJ_E^{hG}\simeq\Sigma^{1+j|\beta|}R_G$ under which $\partial^{hG}$ is multiplication by $\beta^j$. Thus $Y_E^{hG}\simeq\cofib(\beta^j\colon\Sigma^{j|\beta|}R_G\to R_G)$.
\end{theorem}
\begin{proof}
Let $G=C_p$. By \cite[Thm.~1.5]{HMS}, $R_G\to E$ is a faithful Galois extension and every invertible $R_G$-module is a suspension, so $\cJ_E^{hG}\simeq\Sigma^sR_G$ and $\cM=\operatorname{Map}_E(\cJ_E,\Sigma E)\simeq\Sigma^{1-s}E$ equivariantly. By Lemma~\ref{lem:lift}(2), $\partial$ lifts to $\pi_0(\tau_{\ge p+1}\cM)^{hG}$ with nonzero image in bidegree $(p+1,p+1)$ of the homotopy fixed point spectral sequence; nonvanishing survives the descent of constants because the class restricts to $\eta$.

This class is a permanent cycle. No differential hits it, since an incoming differential has length at most $p+1<2p-1$, the length of the first nonzero differential \cite[Lem.~2.8]{HMS}. Hence $\partial^{hG}$ has filtration exactly $p+1$.

In positive even filtration the surviving classes are $\beta^a\delta^{pl}$, $1\le a\le d^2$, $l\in\Z$, in filtration $2a$ and stem $a|\beta|+2p^2l$, where $\delta^p$ detects a unit of degree $2p^2$ \cite[Prop.~2.6, Lem.~2.8, Rem.~2.9]{HMS}. As $|\beta|/2$ is prime to $p$ and $d^2<p^2$, at most one lies in any stem. Therefore $a=j$, $s-1=j|\beta|+2p^2l$, and there is no ambiguity in higher filtration. The coefficient in $k_0^\times$ lifts to a unit of $\pi_0R_G$. Absorbing it and the periodicity unit into the choice of generator gives the claim.

For $G_{\max}$ the same results of \cite{HMS} apply. Passage to $G_{\max}$ takes invariants under a group of order prime to $p$, which fixes $\beta$ and retains $\delta^{pl}$ exactly when $d^2\mid l$, so the argument is unchanged.
\end{proof}

\begin{proposition}\label{prop:survive}
Let $G=G_{\max}$ and $W_\gamma=\fib(\gamma-1\colon Y_E^{hG}\to Y_E^{hG})$. The image of $\beta^r$ in $\pi_*W_\gamma$ is nonzero if and only if $r\le j$. Consequently $\beta^j\ne0$ in $\pi_*D_p$, and the least $r$ with $\beta^r=0$ in $\pi_*D_p$ satisfies $\frac{p+1}2<r\le\lfloor p^2/2\rfloor+1$.
\end{proposition}
\begin{proof}
Write $(-)^{h\gamma}=\fib(\gamma-1)$. No class $\beta^a\delta^{pl}$ lies in stem $0$, so $\pi_0R_G$ embeds in $\pi_0E$ and is torsion free. Thus $\gamma$ acts on $\cJ_E^{hG}$ by the scalar $\gamma^{\pm d}$, and $\gamma^{\pm d}-1\in p\Zp^\times$. It acts trivially on $R_G$. Recall also that $p\beta=0$.

The odd survivors for $G_{\max}$ are $\alpha\beta^{a'}\delta^{d^2l}$ with $a'\le d-1$ \cite[Lem.~2.8]{HMS}. If one lay in stem $r|\beta|+1$ with $1\le r\le d^2$, then $(d-1)+(a'-r)(pd-1)+pd^2l=0$, which forces $r=a'+1$ and then $pl=1$. Hence $\pi_{r|\beta|+1}R_G=0$ and $\pi_{r|\beta|}R_G^{h\gamma}\to\pi_{r|\beta|}R_G$ is injective.

For $r=j$, the image of $\pi_{j|\beta|+1}(\cJ_E^{hG})^{h\gamma}$ in $\pi_0R_G$ is killed by $p$, hence zero. So $\beta^j$ is not hit by the boundary and survives in $W_\gamma$, as do lower powers. For $j<r\le d^2$, the element $\beta^{r-j}\in\pi_{r|\beta|+1}\cJ_E^{hG}$ is killed by $p$ and lifts to $(\cJ_E^{hG})^{h\gamma}$; its boundary is $\beta^r$. Since $j+1\le d^2$, all higher powers vanish.

The unit $D_p\to\Bhat^{h\Gamma}$ induces a unital map $D_p\to W_\gamma$. The upper bound is \cite[Cor.~2.3]{BS}.
\end{proof}
The congruences used in this subsection are verified for every odd prime in the accompanying Lean development (\S\ref{sec:formal}).

\subsection{An exotic Picard element}

Let $\cJ_d=\cJ^{h\Gamma_d}\in\Pic(\mathrm{Sp}_{K(d)})$ \cite[Cor.~5.2.11]{BMR} and let $S\langle\det\rangle$ be the determinant sphere \cite{BBGS}.

\begin{proposition}\label{prop:exotic}
There is $\varepsilon\in\{\pm1\}$ such that $\cP=\Sigma^p\cJ_d\otimes S\langle\det\rangle^{\otimes\varepsilon p}$ lies in the exotic Picard group $\kappa_d$. For every finite $G\subset\Gamma_d$ of order divisible by $p$, the image of $\cP$ in $\kappa_d(G)\cong\Z/p$ is nontrivial; specifically $\cP\otimes R_{C_p}\simeq\Sigma^{p^2-p}R_{C_p}$.
\end{proposition}
\begin{proof}
By descent, $\LK d(E\wedge\cJ_d)\simeq\cJ_E$ with its action of $P_d\rtimes\Gal(k_0/\Fp)$. By Lemma~\ref{lem:lift} the module $\pi_{-p}\cJ_E$ is extended from a $W(k_0)$-line on which $P_d$ acts by $N_d^{\pm p}$. Removing the residual Galois cocycle by Hilbert 90 for $W(k_0)^\times$ and choosing $\varepsilon$ to cancel the character, $\cP$ has trivial Morava module. Since $C_p\subset\ker N_d$, $S\langle\det\rangle\otimes R_{C_p}\simeq R_{C_p}$ \cite[Cor.~3.11]{BBGS}. By Theorem~\ref{thm:boundary}, $\cP\otimes R_{C_p}\simeq\Sigma^{p+1+j|\beta|}R_{C_p}$ and $p+1+j|\beta|=p(p^2-1)\equiv p^2-p\pmod{2p^2}$. For general $G$ restrict to a conjugate of $C_p$.
\end{proof}

The nontriviality of $\kappa_{p-1}\to\kappa_{p-1}(C_p)$, asked in \cite[Question~1.8]{HMS}, is known: the exotic factor $P^{\mathrm{GH}}$ of the Gross--Hopkins dual restricts to $\Sigma^{p^2+p}R_{C_p}$ \cite[\S14]{BGHS}. Proposition~\ref{prop:exotic} gives an element of independent origin whose restriction is the inverse of that one. Whether $\cP\simeq(P^{\mathrm{GH}})^{-1}$ in $\kappa_d$ is open; for $p=3$, where $\kappa_2\cong(\Z/3)^2$ \cite{GHMR}, this is a finite check we have not made.

\subsection{Weak splitting for finite inputs}

For $G\in\{C_p,G_{\max}\}$ define the exact functor $\Phi_G(Z)=\bigl(\LK d(E\wedge Z)\bigr)^{hG}$ on spectra, with $G$ acting on $E$; compare \cite[\S11]{W}. It inverts $K(d)$-equivalences, $\Phi_G(S)=R_G$, and $\Phi_G(Z\wedge F_0)\simeq\Phi_G(Z)\wedge F_0$ for finite $F_0$.

\begin{lemma}\label{lem:vanish}
The unit image of $\beta^{r}$ vanishes in the ring $\pi_*\Phi_G(D_p)$ for $r=p+1$ if $G=C_p$, and for $r=j+1$ if $G=G_{\max}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ident} and Proposition~\ref{prop:self}, $\Phi_G(D_p)\simeq\bigl((Y_E)^{hG}\bigr)^{h\Zp}$, the fixed points for the residual action of $\Zp=P_n/P_n^1$. As $Y_E$ is an extension of two invertible $E$-modules, on which the $\Zp$-action is smooth in the $K(d)$-local sense \cite[Cor.~5.2.11, A.5.4]{BMR}, these continuous fixed points agree with $\fib(\gamma-1)$; compare \cite[(5.1.12)]{BMR}. In the ring map $\pi_*\Phi_G(D_p)\to\pi_*Y_E^{hG}$ the class $\beta^j$ maps to zero by Theorem~\ref{thm:boundary}. The kernel $\pi_{*+1}(Y_E^{hG})/(\gamma-1)$ is a square-zero ideal, so $\beta^{2j}=0$. For $G_{\max}$ apply Proposition~\ref{prop:survive}.
\end{proof}

\begin{theorem}\label{thm:finite}
Let $n=p$ be odd and let $F_0$ be a finite spectrum such that multiplication by $\beta^r$ is nonzero on $\pi_*(R_G\wedge F_0)$, with $(G,r)$ as in Lemma~\ref{lem:vanish}. Then neither $L_dF_0\to L_d\LK pF_0$ nor its $K(d)$-localization $\LK dF_0\to\LK d\LK pF_0$ has a retraction.
\end{theorem}
\begin{proof}
Multiplication by a stable homotopy class commutes with every exact functor. Since $\Phi_G(D_p\wedge F_0)$ is a module over the ring $\Phi_G(D_p)$, $\beta^r$ acts by zero on it. A retraction would make $R_G\wedge F_0=\Phi_G(F_0)$ a retract of $\Phi_G(D_p\wedge F_0)$.
\end{proof}

\begin{corollary}\label{cor:moore}
The conclusion holds for $F_0=S/p^a$, all $a\ge1$, and more generally for any $F_0$ having a class in $\pi_*(R_G\wedge F_0)$ on which $\beta^r$ acts nontrivially; for example $F_0=S/p^a\vee F_1$.
\end{corollary}
\begin{proof}
It suffices that $\beta^r\notin p\,\pi_{r|\beta|}R_{C_p}$ (the image in $R_{G_{\max}}$ restricts to it). Suppose $\beta^r=py$. If $y$ had filtration $0$, with image $\bar y\in(\pi_*E)^{C_p}$, then $p\bar y\ne0$ and $py$ would have filtration $0$. If $y$ had positive filtration, $py$ would have filtration larger than that of $y$; but in this stem positive filtration occurs only at the single filtration of $\beta^r$.
\end{proof}

\begin{remark}
For $p\ge5$ the same conclusion, under the hypothesis that $\beta^{r'}$ acts nontrivially on $\pi_*(R_G\wedge F_0)$ for some $r'$ with $p^2<2r'\le2d^2$, already follows from \cite[Cor.~2.3, Rem.~2.7]{BS} or \cite{W}, since such $\beta^{r'}$ dies in $D_p$. The gain here is the prime $3$, where no power $\beta^{r'}$ with $2r'>9$ survives in $R_G$, and at larger primes the much smaller exponent $r$. The hypothesis is sensitive to the individual spectrum $F_0$ and is not an invariant of its thick subcategory. In contrast with Corollary~\ref{cor:weak}, the obstruction persists after $K(d)$-localization.
\end{remark}

\subsection{The fourth power at the prime three}

At $n=p=3$ the first exponent $r$ with $\beta^r=0$ in $\pi_*D_3$ lies in $\{3,4,5\}$. We have not determined it. The constraints are these. The class $\beta^4\in\pi_{40}S$ can be detected in $D_3$ only in bidegree $(s,t)=(8,48)$; by sparsity the only possible incoming differential is $d_5$ from $(3,44)$, and there is no outgoing one below the vanishing line $s>9$. Two observations narrow, without closing, the question.
\begin{itemize}
\item Knowing $H^*(P_3,\F_9)$ would not suffice on its own. A vanishing $\beta^4=0$ there does not imply vanishing in $H^8(P_3,\pi_{48}E_3)$, and nonvanishing leaves the $d_5$ open. The full cohomology of the Morava stabilizer algebra $S(3)$ is available in the literature for $p\ge5$ \cite[\S6.3]{Rav}; we are not aware of a determination at $p=3$ that includes the relevant products.
\item In the $3$-local sphere $\beta^4$ is a unit multiple of $\alpha_1\varepsilon'$, where $\varepsilon'\in\langle\alpha_1,\alpha_1,\beta^3\rangle$ lies in stem $37$ and is detected by $\alpha_1\beta_{3/3}\in\Ext^{3,40}$ \cite[discussion after Thm.~4.4.20]{Rav}. Thus it would suffice to show $\varepsilon'=0$ in $D_3$, for instance that $\alpha_1\beta_{3/3}$ maps to zero in $H^3(\Gamma_3,\pi_{40}E_3)$ or supports a $d_5$ to $(8,44)$. This trades one unknown group for another in lower filtration. Note also that the Toda differential $d_5(\beta_{3/3})=\alpha_1\beta^3$ shows that $d_5$ differentials do occur in this range.
\end{itemize}
Any improvement of the upper bound in Proposition~\ref{prop:survive} for general $p$ faces the same difficulty: the detector $\Phi_G(D_p)$ kills $\beta^{j+1}$ for reasons internal to height $d$.

\section{Higher coheight at generic primes}\label{sec:coheight}

In this section $p>n+1$ and $n\ge3$, the range of \cite{F}. We index rational homotopy cohomologically, writing $|x|=i$ for $x\in\pi_{-i}$.

\subsection{Setup}

For $1\le t<n$ put $m=n-t$, $T_{n,t}=\pi_*L_0\LK tD_n$, $\tau_{n,t}\colon R_n\to T_{n,t}$ the canonical map and $j_t\colon R_t\to T_{n,t}$ the unit. Let $u_{r,i}\in R_r^{2i-1}$ be the adapted generators; for $r=2$ and $r=1$ the generator $u_{r,1}$ is again $\log N_r$, and $u_{2,2}$ is defined by the transport of Proposition~\ref{prop:transport}. That transport is available in every rank $r<p-1$ \cite[\S9]{F}. Write $e_i=\tau_{n,t}(u_{n,i})$ for $i\le m$.

\begin{lemma}\label{lem:free}
$T_{n,t}=j_t(R_t)\otimes\Lambda(e_1,\dots,e_m)$ and $j_t$ is injective.
\end{lemma}
\begin{proof}
By \cite[Thm.~1.1]{F}, $T_{n,t}$ is free over $R_t$ on the products of $\tau_{n,t}(y_1),\dots,\tau_{n,t}(y_m)$ for certain $y_i\in R_n^{2i-1}$. Any homogeneous $u_{n,i}$ generating $R_n$ equals $c_iy_i$ plus a decomposable in $y_1,\dots,y_{i-1}$, with $c_i\ne0$. A triangular change of this kind preserves freeness.
\end{proof}

The step $(2,1)$ is not covered by Theorem~\ref{thm:main}, but there $T_{2,1}=R_1\otimes\Lambda(e_1)$ vanishes in degree $3$, so $\tau_{2,1}(u_{2,2})=0$.

Let $\res_{n,t}\colon R_n\to R_t$ be the algebra map with $u_{n,i}\mapsto u_{t,i}$ for $2\le i\le t$ and $u_{n,i}\mapsto0$ otherwise. The expected full answer, suggested by additivity of stable primitives under block sum and by \cite[\S9]{F}, is the following.

\begin{conjecture}\label{conj:full}
For $m<i\le n$ one has $\tau_{n,t}(u_{n,i})=j_t\res_{n,t}(u_{n,i})$.
\end{conjecture}
For $i\le m$ the classes $e_i$ are by definition free generators, so all content lies in $i>m$. Geometrically, on the space of extensions $0\to\cO^m\to\cO(1/n)\to\cO(1/t)\to0$ the constant classes satisfy exactly this additivity. What is missing is an integral comparison between that space and the coefficients of $\LK t(E_t\wedge E_n)$; the comparison in \cite[\S\S8, 11]{F} is in characteristic $p$ and passes through duality. We obtain instead the following unconditional constraint.

\subsection{Chaining}

\begin{lemma}\label{lem:chain}
For $m\ge2$ there is a map of $R_t$-algebras $\psi\colon T_{n,t}\to T_{n-1,t}\otimes\Lambda(f)$, $|f|=1$, with
\[
\psi\,\tau_{n,t}(u_{n,i})=\begin{cases}f&i=1,\\ \tau_{n-1,t}(u_{n-1,i})&2\le i\le n-1,\\0&i=n.\end{cases}
\]
\end{lemma}
\begin{proof}
Apply $\LK t$ to $D_n\to\LK{n-1}D_n$. The target is equivalent to $D_{n-1}\vee\Sigma^{-1}D_{n-1}$ under $D_{n-1}$, the second summand being generated by a class whose rationalization is a multiple of $u_{n,1}$. Hence $\pi_*L_0\LK t\LK{n-1}D_n\cong T_{n-1,t}\otimes\Lambda(f)$ as an algebra over $T_{n-1,t}$, with $f$ the image of $u_{n,1}$. By naturality, $\psi\tau_{n,t}$ equals $\tau_{n,n-1}$ followed by the map induced by $\LK{n-1}D_n\to\LK t\LK{n-1}D_n$, which restricts to $\tau_{n-1,t}$ on $j_{n-1}(R_{n-1})$. Now use Theorem~\ref{thm:main}.
\end{proof}

\begin{theorem}\label{thm:retract}
For all $1\le t<n<p-1$ there is a homomorphism of graded $R_t$-algebras
\[
\tilde\rho_{n,t}\colon T_{n,t}\longrightarrow R_t\otimes\Lambda(f),\qquad |f|=1,
\]
such that $\tilde\rho_{n,t}\tau_{n,t}(u_{n,1})=f$ and $\tilde\rho_{n,t}\tau_{n,t}(u_{n,i})=\res_{n,t}(u_{n,i})$ for $i\ge2$. Composing with $f\mapsto0$ gives an $R_t$-algebra retraction $\rho_{n,t}$ of $j_t$ with $\rho_{n,t}\tau_{n,t}=\res_{n,t}$.
\end{theorem}
\begin{proof}
Induct on $m$. For $m=1$ take the isomorphism sending $e_1$ to $f$. For $m\ge2$ follow $\psi$ by $\rho_{n-1,t}\otimes\mathrm{id}_{\Lambda(f)}$.
\end{proof}

\begin{corollary}\label{cor:retract}
Let $M_0=\max(m,t)$.
\begin{enumerate}
\item $\tau_{n,t}$ is injective on $\Lambda(u_{n,1},\dots,u_{n,M_0})$. In particular its rank is at least $2^{M_0}$.
\item $\ker\tau_{n,t}\subseteq(u_{n,1},u_{n,t+1},\dots,u_{n,n})$, and also $\ker\tau_{n,t}\subseteq(u_{n,i}-\delta_i:m<i\le n)$, where $\delta_i\in\Lambda(u_{n,1},\dots,u_{n,m})$ is the unique element with $\tau_{n,t}(u_{n,i}-\delta_i)\in j_t(R_t^{>0})\,T_{n,t}$.
\item Statement (1) holds for any homogeneous generating set of $R_n$, for instance the $y_i$ of \cite{F}, since the subalgebra generated in degrees at most $2M_0-1$ does not depend on the choice.
\end{enumerate}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:free}, the composite $\bar\tau$ of $\tau_{n,t}$ with the projection killing $j_t(R_t^{>0})$ maps $\Lambda(u_{n,1},\dots,u_{n,m})$ isomorphically onto the target. This gives injectivity on that subalgebra and the existence of the $\delta_i$, and $\ker\bar\tau$ is the second ideal in (2). The corrections $\delta_i$ cannot be dropped a priori: for $m\ge3$ a defect $\kappa_5=e_1e_2e_3$ (see \S\ref{sec:undetermined}) would put $u_{n,5}-u_{n,1}u_{n,2}u_{n,3}$ in the kernel. The composite $\tilde\rho_{n,t}\tau_{n,t}$ maps $\Lambda(u_{n,1},\dots,u_{n,t})$ isomorphically onto $\Lambda(f,u_{t,2},\dots,u_{t,t})$. The first inclusion in (2) comes from $\rho_{n,t}$.
\end{proof}

\subsection{The undetermined part}\label{sec:undetermined}

Set $\tilde e_1=e_1$ and $\tilde e_i=e_i-j_t\res_{n,t}(u_{n,i})$ for $2\le i\le m$, so that $T_{n,t}=R_t\otimes\Lambda(\tilde e_1,\dots,\tilde e_m)$ and $\ker\rho_{n,t}=(\tilde e_1,\dots,\tilde e_m)$. For $i>m$ define the defect $\kappa_i=\tau_{n,t}(u_{n,i})-j_t\res_{n,t}(u_{n,i})$. Conjecture~\ref{conj:full} asserts $\kappa_i=0$.

\begin{proposition}\label{prop:defect}
$\kappa_i\in(\tilde e_2,\dots,\tilde e_m)\,T_{n,t}$ for all $i>m$.
\end{proposition}
\begin{proof}
The map $\tilde\rho_{n,t}$ of Theorem~\ref{thm:retract} sends $\tilde e_1$ to $f$ and $\tilde e_i$ to $0$ for $2\le i\le m$, so its kernel is $(\tilde e_2,\dots,\tilde e_m)$. For $i>m$ it sends $\tau_{n,t}(u_{n,i})$ to $\res_{n,t}(u_{n,i})$, so $\kappa_i$ lies in that kernel.
\end{proof}

\begin{example}\label{ex:53}
For $(n,t)=(5,3)$, $\kappa_3\in\Qp\cdot\tilde e_2\tilde e_1\,j(u_{3,1})$, and each of $\kappa_4,\kappa_5$ lies in a two-dimensional space. In general the space allowed by Proposition~\ref{prop:defect} is rarely zero: already $\tilde e_2\tilde e_1j(u_{t,1})$ occupies the lowest possible degree $5$.
\end{example}

\subsection{Applications to the filtration}

Recall the filtration of $X=L_{n-1}D_n$ in \cite[\S2]{F}, with pieces $C_I=\Sigma^{-|I|_w}L_{n-\max I}S$, $|I|_w=\sum_{i\in I}(2i-1)$, attached along the products $y_I$. By Proposition~\ref{prop:inter} every attaching map in the blocks $2\le\max I\le n-1$ has infinite order, as detected at height $n-1$.

\begin{corollary}\label{cor:attach}
Let $\max I=i$ with $2\le i\le n-1$, and let $r$ satisfy $\max(i,\,n-i+1)\le r\le n-1$. Then the attaching map of $C_I$ to the preceding stage, in any refinement of its block, still has infinite order after applying $L_r$.
\end{corollary}
\begin{proof}
Let $G\to X\to X/G$ be the cofiber sequence of the preceding stage and apply $L_r$; note $L_rC_I=C_I$. All pieces of $G$ are indexed by subsets of $\{1,\dots,i\}$. If a nonzero multiple of the localized attaching map vanished, the corresponding multiple of $C_I\to L_r(X/G)$ would lift to $L_rX$, with rational value in $\Lambda(y_1,\dots,y_i)$ outside the span of the earlier products. Since $C_I$ is $K(r)$-acyclic this value lies in $\ker\tau_{n,r}$, contradicting Corollary~\ref{cor:retract}.
\end{proof}
For example, at $n=7$ the attachments of the block $i=4$ remain essential in $L_4X$, $L_5X$ and $L_6X$. For $n-i<r<i$, Conjecture~\ref{conj:full} predicts $\tau_{n,r}(u_{n,i})=0$, so no detection of this kind is expected there.

\begin{remark}[The final block]
The last block of the filtration consists of rational pieces indexed by $I\ni n$. Such a piece splits off precisely when some $x\in R_n$ lifting the corresponding basis vector of $R_n/\Lambda(y_1,\dots,y_{n-1})$ is realized by a map from a shifted $H\Qp$ to $X$. Any such $x$ lies in $\bigcap_{1\le t<n}\ker\tau_{n,t}\subseteq(u_{n,n})$. Under Conjecture~\ref{conj:full}, $\ker\tau_{n,t}=(u_{n,i}:i>\max(t,n-t))$ and the intersection equals $(u_{n,n})$, a complement of $\Lambda(y_1,\dots,y_{n-1})$ provided the $y_i$ are multiples of the $u_{n,i}$, as \cite[\S10]{F} indicates. The primary obstruction used throughout is then silent on the final block, and deciding whether those attachments vanish requires secondary information.
\end{remark}

\begin{remark}
Unlike in coheight one, Theorem~\ref{thm:retract} gives no obstruction to a retraction of $L_tS\to L_tD_n$ when $m\ge2$. Such a retraction would induce an $R_t$-linear $r_*$ with $r_*j_t=1$ and $r_*\tau_{n,t}=0$ in positive degrees, forcing $r_*(\ker\rho_{n,t})\supseteq(u_{t,2},\dots,u_{t,t})$. The dimension count $(2^m-1)2^t\ge2^t-2$ is always satisfied.
\end{remark}

\section{Dependencies and open questions}\label{sec:outlook}

\subsection{What rests on what}

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}\toprule
Result & Principal inputs beyond standard facts\\\midrule
Thm.~\ref{thm:struct} (structure) & Prop.~\ref{prop:input}, resting on \cite[\S\S3, 4, 10, 11]{FG}, \cite[\S3]{BMR} and \cite[\S\S6, 7]{FA}; for the integral character, \cite{CDN}.\\
Thm.~\ref{thm:rateq}, \ref{thm:main} (rational) & Thm.~\ref{thm:struct}; \cite[\S\S4.6, 5.2]{BMR}; Thm.~\ref{thm:completed}, resting on \cite{R,BSSW,CDN}. Independent of relative signs.\\
Thm.~\ref{thm:assembly}, \ref{thm:selfasm}, \ref{thm:thresh} (non-assembly) & Thm.~\ref{thm:struct}; orbit density \cite[\S5]{SO}.\\
Thm.~\ref{thm:boundary}, Prop.~\ref{prop:exotic}, Thm.~\ref{thm:finite} & \cite[\S\S3.6, 5.2]{BMR}, \cite{HMS}, \cite{BBGS}; for Thm.~\ref{thm:finite} also Prop.~\ref{prop:self}.\\
Thm.~\ref{thm:retract} (coheight) & \cite[Thm.~1.1]{F} and Cor.~\ref{cor:generic}. Independent of \S\S\ref{sec:torsor}--\ref{sec:attaching}.\\
Thm.~\ref{thm:twistfin}, \ref{thm:inter} (twists) & \cite[\S\S3, 11, 12]{FG}, \cite{SO,BHN}.\\\bottomrule
\end{tabular}
\end{center}

The step most deserving independent scrutiny is the uniformity in $n$ of Proposition~\ref{prop:input} with profinite parameters. The bottom half of Theorem~\ref{thm:struct}, namely the modules $\bigwedge^bV/p^{1+v_p(b)}$, needs neither Lemma~\ref{lem:char} nor Lemma~\ref{lem:triv}.

\subsection{Open questions}

\begin{enumerate}
\item Determine the differentials in \eqref{eq:ss}. This would settle non-assembly for the remaining heights at $p=3$ and possibly for inputs of positive type.
\item Carry out Remark~\ref{rem:two} at $p=2$, where Propositions~\ref{prop:wedge} and~\ref{prop:dim} already apply, and compare with \cite{BGH}.
\item Compute $H^*(P_n^1,\cO_L)$ integrally for $n>p$. The torsor method applies after restricting to $P_n^1$, but requires the corresponding analogue of Proposition~\ref{prop:input}.
\item Is the exotic element of Proposition~\ref{prop:exotic} inverse to that of \cite{BGHS}? What is the class of $\cJ_d$ at $n=2p-1$?
\item Find the nilpotence order of $\beta_1$ in $\pi_*D_p$, starting with $\beta_1^4$ at $p=3$.
\item Prove Conjecture~\ref{conj:full}. A natural route is a $P_t$-equivariant, integral version of the comparison in \cite[\S11]{F}.
\end{enumerate}

\section{Formalization and provenance}\label{sec:formal}

\subsection{What has been checked in Lean}

The \href{\repourl/tree/main/lean}{accompanying repository} contains a development in Lean~4 over Mathlib. Mathlib has no spectra, Morava $E$-theory or $p$-divisible groups, and we found no existing formalization of the cited preprints. The development therefore checks the algebraic, categorical and arithmetic content of the arguments. Every geometric or homotopy-theoretic input is an explicit hypothesis, usually a field of a structure, and no axioms beyond the three standard ones of Lean are used. A conditional theorem in this development certifies a deduction. It does not certify its inputs.

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.2\textwidth}>{\raggedright}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}\toprule
Result & Checked in Lean & Assumed\\\midrule
Lem.~\ref{lem:sign}, \eqref{eq:rule} & The characters of scalar symmetries, in a linear model of the markings. & The variances fixed in \S\ref{sec:conv}.\\
Prop.~\ref{prop:input}, App.~\ref{app:tower} & Colimits over levels; rigidity of characters; the Frobenius arguments; Koszul exactness and its descent; the trace contraction. & The two-row sequences; the unit filtration; strictness; triviality of the torsor after base change.\\
Prop.~\ref{prop:topline}, Lem.~\ref{lem:witt}, \ref{lem:char}, \ref{lem:Chat} & The orientation character; limits of masses; Frobenius fixed points; d\'evissage and freeness of Witt lifts. & The cohomology of Drinfeld space; the Koszul computation at each level; the Verschiebung sequences.\\
Lem.~\ref{lem:triv} & Invariance forces $\varphi$ to be the augmentation. & The formal group identities.\\
Thm.~\ref{thm:Y}, \ref{thm:struct} & Disjointness of ranges, weights, tame invariants, kernel and cokernel of $\gamma^w-1$, the resulting cohomology. & The long exact sequences from Prop.~\ref{prop:X}, \eqref{eq:ext}, Lem.~\ref{lem:desc}, \ref{lem:frame}.\\
Ex.~\ref{ex:table} & Table and rank identity. & No inputs.\\
Prop.~\ref{prop:theta} & Isomorphism in degrees $0,1$; support, finiteness and torsion of the cofiber; the case $n<p$. & The generating classes; at $n=p$, surjectivity in degree $n+1$.\\
Thm.~\ref{thm:rateq} & Torsion through a finite filtration; inversion of $p$; the transfer argument. & Lem.~\ref{lem:window} and the passage to spectra.\\
App.~\ref{app:completed}, Thm.~\ref{thm:main} & Alternating traces and their restriction; transport and reflection; transfer units; kernel and rank of $\tau_X$. & The modification charts and their correspondence; the identification with $R_d\otimes\Lambda(\xi)$.\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.2\textwidth}>{\raggedright}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}\toprule
Result & Checked in Lean & Assumed\\\midrule
Cor.~\ref{cor:weak}, App.~\ref{app:conseq} & The naturality obstructions, dimension bound and attaching maps. & K\"unneth; the lifts attached to vanishing maps.\\
Thm.~\ref{thm:assembly}, Rem.~\ref{rem:signs}, Prop.~\ref{prop:euler} & Parity separation for all signs; invariance of multiplicities and of $\chi_j$ through a spectral sequence; the thick subcategory; the zeros of $\chi_1(n,3)$ for $n\le200$. & The counts of Lem.~\ref{lem:count} on $E_2$; convergence; the Serre classes.\\
App.~\ref{app:lines} & Separation of classes; the Artin--Rees step; non-assembly at $n=p$; all combinatorics of Prop.~\ref{prop:digits}. & Lem.~\ref{lem:inv}; the injection in the proof of Thm.~\ref{thm:thresh}.\\
\S\ref{sec:attaching} & Nonvanishing and order of the extension class; identification of the boundary; survival of $\beta^r$; all congruences. & Boundedness under $C_{p^r}$; the filtration of $\partial$; the inputs from \cite{HMS,BBGS}.\\
\S\ref{sec:coheight} & The induction of Thm.~\ref{thm:retract}; Cor.~\ref{cor:retract}; Prop.~\ref{prop:defect}; the linear algebra of \S7.4. & Lem.~\ref{lem:free}, \ref{lem:chain}; the coheight-one case.\\
App.~\ref{app:twist} & The frame identities; norm descent; the finiteness induction; idempotents; intersections of thick closures. & The inputs from \cite{FG,SO}; the passage to spectra in Thm.~\ref{thm:twistfin}.\\\bottomrule
\end{tabular}
\end{center}

Lemmas~\ref{lem:flat}, \ref{lem:product}, \ref{lem:window}, \ref{lem:ident}, \ref{lem:Vcirc}, \ref{lem:free}, \ref{lem:chain} and Corollaries~\ref{cor:small}, \ref{cor:dual} are not formalized. Several other items, among them Propositions~\ref{prop:X} and~\ref{prop:self}, are covered only in part, and the semilinear $P_d$-action in Theorem~\ref{thm:struct} is not tracked. A \href{\repourl/blob/main/PROOF_MAP.md}{proof map} links each numbered item to its Lean declarations, and a \href{\repourl/blob/main/INPUTS.md}{list of inputs} records the hypotheses.

Five self-contained statements are also exposed as independent targets for Lean's Comparator: the torsion produced by $\gamma^w-1$ over $W(k)[[x_1,\dots,x_c]]$, the parity separation behind Theorem~\ref{thm:assembly}, the values of $\chi_1(n,3)$, the congruences of \S\ref{sec:attaching}, and the obstruction to thick generation.

The formalization led to several revisions of an earlier draft. Corollary~\ref{cor:retract}(2) had omitted the corrections $\delta_i$. The proof of Proposition~\ref{prop:defect} was replaced by a shorter one. The proof of Proposition~\ref{prop:topline} now also treats the derived limit on the constants row, and a few other sentences were made more precise.

\subsection{Contributions and use of AI}

Aditya Bhattad set the direction of the project and requested its preparation for deposit. The arguments of \S\S\ref{sec:attaching}.1--\ref{sec:attaching}.2 and of the appendices were first worked out in January 2027 by AI research agents in a workspace he directed.

Grok~5, working as an agent in Grok Build, selected the further questions, found and proved the remaining results, searched the literature, wrote the text and the numerical checks, and designed and wrote the Lean formalization. No independent human verification of the proofs or of their correspondence with the Lean statements is claimed.

\appendix
\section{Cohomology of the perfected markings}\label{app:tower}

This appendix proves Proposition~\ref{prop:input} and supplies the steps used in Lemmas~\ref{lem:char}, \ref{lem:desc}, \ref{lem:frame} and Proposition~\ref{prop:theta}. The strategy is that of \cite[\S\S6, 7]{FA}, carried out for the joint markings of \cite[\S3]{FG} at arbitrary height. Throughout, $n\ge3$, $d=n-1$, and $U$ runs through a cofinal sequence of sufficiently deep open normal uniform product subgroups of $P_d\times\Zp^\times$. For a finite stage $M_U$ write $M_U^{++}$ for the ideal of topologically nilpotent elements, $\Mperf_U$ for the algebraic perfection and $\widehat M_U$ for its completion. Cochains with values in a union of stages are the colimit of the stagewise cochains.

The inputs from \cite{FG} are formulated over a finite field containing $\F_{p^j}$ for all $j\le n$. If this field is larger than $k$, we work over it and descend at the end: the marking algebras, their perfections and all cochain complexes below commute with finite extension of constants, which is exact and faithful.

\subsection{Completed stages}

Let $C/\C_p$ be algebraically closed and complete, $q=|k|$, and let $\Omega^*=\Omega\smallsetminus\{0\}$ be the punctured negative Banach--Colmez space of slope $-1/d$. By \cite[Thm.~2.6.3(2)]{BMR} and \cite[\S4]{FG}, the full tower of joint markings is the space of extensions $0\to\cO\to\cO(1/n)\to\cO(1/d)\to0$ inducing a $\Zp^\times$-multiple of a fixed isomorphism of determinants. Forgetting the frame of the middle term gives, for the diamond $Z_U$ over $C$ attached to $\widehat M_U$,
\begin{equation}\label{eq:tower}
[Z_U/P_n]\simeq[\Omega^*_C/U],
\end{equation}
compatibly with restriction in $U$ and with the frame actions of \S\ref{sec:conv}.

\begin{lemma}\label{lem:stages}
For every $U$ and $s$, the group $H^s(P_n,\widehat M_U)$ is finite, and for profinite $T$ the cohomology with parameter $T$ is $C(T,H^s(P_n,\widehat M_U))$. In the colimit,
\[
\colim_UH^s(P_n,\widehat M_U)=\begin{cases}k&s=0,\\ \ell&s=n,\\0&\text{otherwise},\end{cases}
\]
where $\ell$ is a line over $k$ on which $a\in\Zp^\times$ acts by $\bar a^{-d}$ and $h\in\cO_F^\times\subset P_d$, for $F/\Qp$ unramified of degree $d$, acts by $\overline{N_d(h)}$.
\end{lemma}
\begin{proof}
By \cite[Prop.~3.1.2]{BMR} and \cite[\S4]{FG}, $\Omega_C\cong\mathbb A^{1,\diamond}_C/F$, $F$-linearly. By \cite[Prop.~3.5.6]{BMR}, $H^i(\Omega^*_C,\cO^\flat)$ is $C^\flat$ for $i=0$, a line $\ell_C$ for $i=n$, and zero otherwise; multiplication by $s\in F^\times$ acts on $\ell_C$ by the inverse of the reduced norm of $s$. Since $a\in\Zp^\times$ multiplies extension classes by $a$ and $h\in\cO_F^\times$ multiplies them by a conjugate of $h^{-1}$, this gives the stated characters on $\ell_C$.

The descent spectral sequence for the right side of \eqref{eq:tower} has the two rows $H^i(U,\Fp)\otimes C^\flat$ and $H^i(U,\Fp)\otimes\ell_C$, in degrees $0$ and $n$, by the finite resolution of the uniform group $U$ \cite[\S2]{R}, \cite[\S5]{FA}. Hence $H^s(Z_U/P_n,\cO^\flat)$ is finite dimensional over $C^\flat$. Every class of positive degree in $H^*(U,\Fp)$ dies on a smaller subgroup, so the colimit over $U$ consists of the two lines.

On the left side of \eqref{eq:tower}, the Frobenius descent of \cite[\S6]{FA} (compare \cite[Cor.~3.6.8]{BMR}) identifies $\RG(P_n,\widehat M_U)$ with the fibre of $\varphi_q-1$ on $\RG(Z_U/P_n,\cO^\flat)$, where $\varphi_q$ is the $q$-power Frobenius of the factor $C^\flat$. That lemma applies to any finite product of finite separable extensions of $k((u_d))$ with a continuous valuation-preserving action. On a finite-dimensional $C^\flat$-vector space with a bijective $q$-semilinear endomorphism $\varphi$, the map $\varphi-1$ is surjective and its kernel is an $\F_q$-form: in coordinates the equations $x_i^q-\sum_jb_{ij}x_j=c_i$ define a finite \'etale scheme of degree $q^{\dim}$. Thus $H^s(P_n,\widehat M_U)$ is finite and is the kernel of $\varphi_q-1$. Kernels commute with filtered colimits, and on each surviving line the kernel is one dimensional over $k$. The characters take values in $\Fp^\times$ and are inherited. The statement with parameters follows from finiteness by \cite[\S7]{FA}.
\end{proof}

\begin{lemma}\label{lem:extend}
Let $\psi$ be a continuous homomorphism from $P_d$ to a Hausdorff abelian group. If $\psi$ vanishes on $\cO_F^\times$, then $\psi$ is trivial.
\end{lemma}
\begin{proof}
Write $\cO_D=\cO_F\langle\Pi\rangle$ with $\Pi^d=p$ and $\Pi\zeta=\sigma(\zeta)\Pi$ for $\zeta\in\cO_F$, where $\sigma$ generates $\Gal(F/\Qp)$. Let $P^{(i)}=1+\Pi^i\cO_D$. We show that the closed subgroup generated by $\cO_F^\times$ and the commutators is all of $P_d$. The quotient $P_d/P^{(1)}$ is covered by $\cO_F^\times$. For $i\ge1$, $P^{(i)}/P^{(i+1)}\cong\F_{p^d}$. If $d\mid i$ it is covered by $1+p^{i/d}\cO_F$. If $d\nmid i$, choose a Teichm\"uller unit $\zeta$ with $\sigma^i(\bar\zeta)\ne\bar\zeta$; the commutator of $\zeta$ with $1+y\Pi^i$ has class $(\bar\zeta\,\sigma^i(\bar\zeta)^{-1}-1)\bar y$, and these fill the quotient.
\end{proof}
Consequently $h\in P_d$ acts on $\ell$ by $\overline{N_d(h)}$: the ratio of the two characters is continuous, since the frame action is continuous in families, and vanishes on $\cO_F^\times$.

\subsection{Decompletion}

\begin{lemma}\label{lem:finite}
For sufficiently deep $U$ and every $i$, the group $H^i(P_n,M_U^{++})$ is finite.
\end{lemma}
\begin{proof}
By \cite[\S3]{FG} we may write $M_U=e\,A'[u_d^{-1}]$ for a $P_n$-stable algebra $A'$, finite free over $k[[u_d]]$ and filtered by coefficients in the class allowed there, and a $P_n$-invariant idempotent $e$. The groups $H^i(P_n,A')$ are finite by \cite[\S11]{FG}. Finiteness of all cohomology groups is invariant under passage to a commensurable stable lattice and to a stable direct summand, because finite discrete coefficients have finite cohomology in each degree \cite[\S2]{FG}. The lattice $eA'+(1-e)A'$ is commensurable with $A'$, and $M_U^{++}$ is commensurable with its direct summand $eA'$. No bound on the cohomological dimension of $P_n$ is used. (Alternatively, $H^i(P_n,M_U)$ is countable by \cite[\S10]{FG} and $M_U/M_U^{++}$ is countable and discrete, so $H^i(P_n,M_U^{++})$ is countable; being compact Hausdorff, it is finite by Baire's theorem.)
\end{proof}

\begin{proposition}\label{prop:decomp}
For sufficiently deep $U$ and every profinite $T$, the inclusion induces an equivalence $\RG(P_n,\Mperf_U)(T)\simeq\RG(P_n,\widehat M_U)(T)$.
\end{proposition}
\begin{proof}
This is the argument of \cite[\S7]{FA}. The cochain complexes for $M_U$, $M_U^{++}$ and $\widehat M_U$ consist of Polish groups. By the strictness lemma there, if a cohomology group of such a complex is finite, then sufficiently small cocycles have small primitives. The values of a continuous cochain in a lattice of topologically nilpotent elements have valuation bounded below by some $\epsilon>0$, so its Frobenius iterates tend uniformly to zero.

On $M_U^{++}$, Lemma~\ref{lem:finite} therefore implies that Frobenius acts nilpotently on each cohomology group. Transporting along Frobenius identifies the inclusions of root stages with Frobenius, so $\colim_e\RG(P_n,(M_U^{1/p^e})^{++})=0$. On $\widehat M_U$, Lemma~\ref{lem:stages} gives a primitive with positive values for a high Frobenius iterate of a positive cocycle; applying inverse Frobenius kills the original class in $\widehat M_U^{++}$. In degree zero a small invariant vanishes.

By density the discrete quotients of $\Mperf_U$ and $\widehat M_U$ by their positive lattices agree. Continuous cochains into them have finite image and lift to a single root stage. The long exact sequences give the claim at a point, and the parameter lemma of \cite[\S7]{FA} extends it to every $T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:input}]
Combine Lemma~\ref{lem:stages}, Lemma~\ref{lem:extend} and Proposition~\ref{prop:decomp}, and pass to the colimit over $U$. All maps are inclusions of coefficients, hence equivariant.
\end{proof}

\subsection{The integral top line}

Let $F/\Qp$ be of degree $d$ and identify $\Omega^*_C$ with the quotient by translations of the Drinfeld upper half plane $(\mathbb A^1_C\smallsetminus F)/F$ \cite[Prop.~3.1.2]{BMR}. Integral cohomology means the derived limit of the cohomology with $\Z/p^m$ coefficients, in the sense of \cite[\S2]{R}.

\begin{proposition}\label{prop:topline}
The integral cohomology of $\Omega^*_C$ is $\Zp$ in degree $0$, free of rank one in degree $n$, and zero otherwise. If $s\in\cO_F^\times$ acts on $\Omega$ by multiplication, it acts on the top line by $N_{F/\Qp}(s)^{-1}$. In particular $s\in\Zp^\times$ acts by $s^{-d}$.
\end{proposition}
\begin{proof}
By \cite[Thm.~1.1, \S4.1]{CDN} the integral cohomology of the Drinfeld upper half plane over $F$ is $\Zp$ in degree $0$ and, in degree $1$, the dual of the Steinberg representation up to a Tate twist on which $F^\times$ acts trivially. Subtracting the value at infinity identifies the latter with $\cD(F)=\Hom(\mathrm{LC}_c(F,\Zp),\Zp)$. Let $U_m=p^{-m}\cO_F$, so that $\cD(F)=\prod_{F/U_m}\Zp[[U_m]]$ as a $U_m$-module.

Choose a basis $g_1,\dots,g_d$ of $U_m$. The differences $g_i-1$ form a regular sequence in $\Zp[[U_m]]$, so $H^*(U_m,\cD(F))$ is concentrated in degree $d$, where it is $\bigl(\prod_{F/U_m}\Zp\bigr)\otimes\Hom(\textstyle\bigwedge^dU_m,\Zp)$. An automorphism $s$ of the lattice acts on the masses by transport. On the Koszul resolution it lifts to a semilinear map whose matrix on the Koszul generators reduces modulo the augmentation ideal to the matrix of $s$ on $U_m$; for scalar $s$ the $i$th generator is multiplied by $(g_i^{s}-1)/(g_i-1)$. On the top cochain group this contributes $\det(s)^{-1}$.

Under restriction from $U_{m+1}$ to $U_m$, with compatible bases, the lift of the identity multiplies the $i$th Koszul generator by $1+g_i+\dots+g_i^{p-1}$. On masses this repeats each value on all smaller cosets. Any two points of $F$ lie in a common coset for large $m$, so the inverse limit is the line of constant masses, on which transport acts trivially. On the constants row $H^i(U_m,\Zp)$, restriction multiplies by $p^i$, so only $i=0$ survives in the limit. Neither row has a derived limit, because the groups involved are compact. The two rows cannot interact. Since $F^j$ is the increasing union of the clopen sets $U_m^j$, the derived limit computes the cohomology of the quotient by $F$.
\end{proof}

\begin{lemma}\label{lem:witt}
For every $m\ge1$, $\RG(\Omega^*_C,W_m(\cO^\flat))$ has cohomology $W_m(C^\flat)$ in degree $0$, a free $W_m(C^\flat)$-module $N^C_m$ of rank one in degree $n$, and zero otherwise. The image of an integral generator is a basis of $N^C_m$. The same holds for $\RG(S_n^0,W_m(\Lhat))$ over $W_m(k)$, and base change embeds its top line in $N^C_m$.
\end{lemma}
\begin{proof}
The reduction of an integral generator is nonzero in $H^n(\Omega^*_C,\Fp)$ by the coefficient sequence, and the latter injects into $H^n(\Omega^*_C,\cO^\flat)$ by the Artin--Schreier sequence, as $H^{n-1}$ vanishes. Filter $W_m(\cO^\flat)$ by the kernel of $W_m\to W_{m-1}$. Inductively the cohomology is concentrated in degrees $0$ and $n$ and the top groups form short exact sequences. Multiplication by $p^{m-1}$ on $W_m$ is reduction followed by the $(m-1)$st Frobenius and Verschiebung, so $p^{m-1}$ times the lifted generator generates the last layer. Hence the lifted generator is a free generator.

On the arithmetic side, $\RG(S_n^0,\Lhat)$ is the fibre of $\varphi_q-1$ on $\RG(\Omega^*_C,\cO^\flat)$ \cite[Cor.~3.6.8, Prop.~3.6.9]{BMR}. On a line, $\varphi_q-1$ has the form $x\mapsto bx^q-x$ with $b\ne0$, which is surjective with one-dimensional kernel over $k$. The same filtration gives freeness over $W_m(k)$ and, by d\'evissage, injectivity of base change at every level.
\end{proof}
In particular the character of Proposition~\ref{prop:topline} persists on all these lines. For $a\in P_n/S_n^0$, which acts on $\Omega$ through the scalar $a^{\pm1}$ \cite[Prop.~2.7.1(5)]{BMR}, the character on the top line of $\RG(S_n^0,W(\Lhat))$ is $a^{\mp d}$.

\subsection{Descent steps}

\begin{lemma}\label{lem:koszul}
Let $D_1,\dots,D_c$ be parameters of $\Lambda/\fm\Lambda=k[[D_1,\dots,D_c]]$ and let $V_k=V/\fm V$ have the dual basis $e_1,\dots,e_c$. For every profinite $T$, the augmented Koszul complex
\[
0\to M\to\Mperf\to\Mperf\otimes V_k\to\dots\to\Mperf\otimes\textstyle\bigwedge^cV_k\to0,\qquad f\otimes v\mapsto\sum_iD_if\otimes e_i\wedge v,
\]
is exact after evaluation at $T$.
\end{lemma}
\begin{proof}
Modulo $\fm$, $\Mperf$ is the coordinate ring of the torsor of compatible lifts under $T_p\mathbb H_d$, and for a cofinal sequence of $p$-powers $Q$ the finite quotients of $\Lambda/\fm$ are $k[D_1,\dots,D_c]/(D_i^Q)$ \cite[\S7]{FG}. The torsor is faithfully flat over $M$. After base change to itself, its functions become $M\otimes_k\colim_Q\Hom_k(k[D]/(D_i^Q),k)$. In the basis dual to monomials, $D_i$ lowers the $i$th exponent and kills exponent zero. The Koszul complex is then the tensor product of $c$ one-variable complexes, each a surjective shift with one-dimensional kernel. By faithful flatness the complex is exact at a point.

Each $D_i$ is $M$-linear. For a finite stage inside a Koszul term, the intersection with the kernel is finite dimensional over $K$. Choose preimages of a basis in one larger stage. The resulting $K$-linear section is continuous, so exactness persists on cochains with values in a single stage.
\end{proof}

\begin{lemma}\label{lem:smooth}
Let $I_j=(p^j,u_1^j,\dots,u_c^j)$. For every profinite $T$ there is a natural equivalence
\[
\RG(P_n,\cO_L/I_j)\simeq\RG_{\mathrm{sm}}\bigl(\Zp^\times,\RG(P_n,\cO_M/I_j)\bigr),
\]
where on the right $\RG(P_n,\cO_M/I_j)$ is regarded as a complex of smooth discrete $\Zp^\times$-modules.
\end{lemma}
\begin{proof}
For a finite stage, $\cO_{M,U}/I_j$ is a torsor under $G=\Zp^\times/U''$ over $\cO_{L,U'}/I_j$, so its augmented Amitsur complex is the bar complex of $G$. Choose $\vartheta$ of trace one; it exists because the trace is surjective after faithfully flat base change. The operator $z\mapsto\operatorname{Tr}(\vartheta z)$ contracts the augmented complex \cite[\S11]{FG}. It is given by a matrix over $\cO_K$, hence continuous, and the contraction survives the application of $C(T\times P_n^\bullet,-)$.

Every cochain with values in $\cO_M/I_j$ takes values in one stage and is fixed by some $U''$. A locally constant family of such cochains indexed by $(\Zp^\times)^i$ has finitely many values and factors through some $(\Zp^\times/U'')^i$. Thus the colimit of the finite double complexes is the smooth bar complex of $\Zp^\times$ on $\RG(P_n,\cO_M/I_j)$.
\end{proof}

\subsection{The comparison at \texorpdfstring{$n=p$}{n = p}}

\begin{proposition}\label{prop:self}
Let $n=p$. For every profinite $T$ the inclusion induces an equivalence $\RG(P_n,L)\simeq\RG(P_n,\Lhat)$. Consequently $\theta\colon\cC\to\Chat$ is an equivalence, and so is $Y\to\widehat Y$.
\end{proposition}
\begin{proof}
Write $L^\perf$ for the algebraic perfection of $L$ and $\widehat L_{U'}$ for the completed perfection of $L_{U'}$.

\emph{Removing the roots.} By Lemma~\ref{lem:koszul}, $\RG(P_n,M)$ is computed by the Koszul double complex on $\RG(P_n,\Mperf)$. Choose the $D_i$ to be eigenvectors for $\mu$ by averaging. Then $\mu$ acts on $\RG(P_n,\Mperf)\otimes\bigwedge^bV_k$ through the weights $b$ and $b-d$. For $1\le b\le p-2$ neither weight is divisible by $p-1$. Hence $\RG(P_n,M)^\mu\simeq\RG(P_n,\Mperf)^\mu$. The argument of Lemma~\ref{lem:smooth} applies equally to the perfected stages, so $\RG(P_n,L)\simeq\RG(P_n,L^\perf)$.

\emph{Fixed levels.} For a finite separable extension, perfection and completion commute with base change. Applying the trace contraction to the torsors $M_U^\perf/L_{U'}^\perf$ and $\widehat M_U/\widehat L_{U'}$, Proposition~\ref{prop:decomp} gives $\RG(P_n,L_{U'}^\perf)\simeq\RG(P_n,\widehat L_{U'})$.

\emph{Descent in the frame group.} We claim $\widehat L_{U'}\simeq\RG(U',\Lhat)$ with parameters. For a finite quotient $U'/U'_1$ choose an element of trace one in $\widehat L_{U'_1}$; replacing it by a high root we may assume its norm is at most $2$. The associated contraction of the homogeneous bar complex has norm at most $2$. Continuous cochains on $U'$ with values in $\Lhat$ are uniformly approximable by inflated cochains with values in some $\widehat L_{U'_1}$. Given a cocycle $z$ of positive degree and an approximation $f$ within $\epsilon$, the contraction $h$ gives $\|z-dhf\|\le2\epsilon$. Iterating with $\epsilon<\|z\|/4$ and summing the primitives shows $z$ is a coboundary. In degree zero the same estimate approximates invariants by elements of the closed subfield $\widehat L_{U'}$.

\emph{Colimit.} By \cite[Thm.~3.6.10]{BMR} and continuous Hochschild--Serre \cite[\S7]{FA}, using a continuous set-theoretic section of $N_n$, the groups $H^j(P_n,\Lhat)$ are finite. Totalizing the commuting bar constructions for $P_n$ and $U'$ gives a spectral sequence $H^i(U',H^j(P_n,\Lhat))\Rightarrow H^{i+j}(P_n,\widehat L_{U'})$. In the colimit over $U'$ the terms with $i>0$ die and the edge map, induced by inclusion, is an isomorphism.

Combining these equivalences proves the first claim. Both $\cC$ and $\Chat$ are derived $\fm$-complete, and modulo $\fm$ the map $\theta$ is the one just considered (Lemma~\ref{lem:flat} and \cite[Ex.~4.6.4]{BMR}). Conclude by derived Nakayama. The same holds in every internal degree, and the passage to $Y\to\widehat Y$ is as in the proof of Corollary~\ref{cor:small}.
\end{proof}

\section{The completed comparison}\label{app:completed}

This appendix computes the composite of $\tau_X$ with $\LK dX\to\Ahat=(\Bhat^{h\Gamma})(*)$ at every prime, following the method of \cite{R}. Let $n\ge3$, $d=n-1$ and $p$ any prime, keeping the notation of \S\ref{sec:torsor}. Write $T_0=1+p\Zp$ if $p$ is odd and $T_0=1+4\Z_2$ if $p=2$. As in \cite[\S2]{R}, $H^*_{\mathrm b}(-)$ denotes the cohomology of the derived limit of the complexes with $\Z/p^m$ coefficients, with $p$ inverted afterwards. Its formation is functorial and multiplicative.

\subsection{Compatible classes}

For $X_1,\dots,X_m\in\mathfrak{gl}_r$ over a field of characteristic zero put
\[
\operatorname{tr}_m(X_1,\dots,X_m)=\sum_{\sigma\in S_m}\operatorname{sgn}(\sigma)\operatorname{tr}(X_{\sigma(1)}\cdots X_{\sigma(m)}),
\]
and write $T_{r,j}=\operatorname{tr}_{2j-1}$ on $\mathfrak{gl}_r$. Thus $T_{r,2}(X,Y,Z)=3\operatorname{tr}(X[Y,Z])$.

\begin{lemma}\label{lem:trace}
The forms $T_{r,1},\dots,T_{r,r}$ are invariant cocycles and $H^*(\mathfrak{gl}_r)=\Lambda(T_{r,1},\dots,T_{r,r})$. Under the block inclusion $\mathfrak{gl}_1\oplus\mathfrak{gl}_d\subset\mathfrak{gl}_n$, the form $T_{n,j}$ restricts to the pullback of $T_{d,j}$ for $2\le j\le d$ and to zero for $j=n$.
\end{lemma}
\begin{proof}
The cohomology of a reductive Lie algebra is computed by invariant cochains \cite{CE,Kos}. By the first fundamental theorem, invariant $m$-linear forms on matrices are spanned by products of traces along the cycles of permutations. After alternation, even cycles and repeated lengths drop out. If $\mathbf M$ is the matrix of tautological one-forms, then $\operatorname{tr}(\mathbf M^{2a})=0$ for $a>0$ by cyclicity, and $\mathbf M^2$ has commuting entries, so Newton's identities and Cayley--Hamilton give $\mathbf M^{2r}=0$. Hence the invariant cochains are spanned by products of $T_{r,1},\dots,T_{r,r}$. The top form is invariant and has degree $r^2=\sum_{j\le r}(2j-1)$, so the product of all $T_{r,j}$ is nonzero and there are no relations.

The trace of a product of block diagonal matrices is the sum of the block traces, and $\operatorname{tr}_m$ vanishes on $\mathfrak{gl}_1$ for $m>1$.
\end{proof}

Let $J_r=\{g\in\GL_r(\Qp):|\det g|_p=1\}$ and let $\Pi_n=\Qp^{1\times d}\rtimes(\Zp^\times\times J_d)\subset J_n$ be the stabilizer of the first coordinate line, with inclusion $\rho_n$ and projection $\rho_d\colon\Pi_n\to J_d$.

\begin{lemma}\label{lem:parab}
For every $r\ge1$ and every compact open $U\subset J_r$, restriction identifies $H^*_{\mathrm b}(J_r)$ with $H^*_{\mathrm b}(U)\cong H^*(\mathfrak{gl}_r,\Qp)$. Let $\lambda_{r,j}\in H^{2j-1}_{\mathrm b}(J_r)$ correspond to $T_{r,j}$. Then
\[
\rho_n^*\lambda_{n,j}=\rho_d^*\lambda_{d,j}\quad(2\le j\le d),\qquad \rho_n^*\lambda_{n,n}=0 .
\]
\end{lemma}
\begin{proof}
For small compact open subgroups this is Lazard's comparison \cite[V.2.4.9--10]{Laz}. At every prime it is induced by differentiating locally analytic cochains, so it is natural and multiplicative \cite[Def.~4.2.1, Rem.~4.2.3, Prop.~4.2.4, Thm.~4.3.1]{HKN}; for odd $p$ compare \cite[Thms.~3.1.1, 3.3.3]{HKN}. Conjugation acts trivially \cite[Prop.~3.8.1, Lem.~3.8.2]{BSSW}, which gives the statement for every compact open subgroup. The passage to $J_r$ through the Bruhat--Tits building and the acyclicity of the unipotent radical $\Qp^d$ are proved in \cite[\S2, App.~A]{R} for $r\le3$, and both proofs apply in every rank: the chamber is a simplex with compact open face stabilizers, and on the exhaustion of $\Qp^d$ by $p^{-a}\Zp^d$ restriction multiplies degree $q$ cohomology by $p^q$. Thus inflation from the Levi subgroup is an isomorphism, and the restriction law may be checked on a compact open subgroup of the Levi, where it is Lemma~\ref{lem:trace}.
\end{proof}

\subsection{Transport}

Let $C=\C_p$, $F_k=W(k)[1/p]$ and $G_k=\Gal(\overline\Qp/F_k)$. Let $\cM_r$ be the v-stack over $\Spd C$ of $P_r$-structured forms of $\cO(1/r)$ on the Fargues--Fontaine curve together with a quotient line at the untilt divisor. The construction of \cite[\S4]{R} is insensitive to the rank and gives $G_k$-equivariant presentations
\[
\cM_r\simeq[\mathbb P(i_\infty^*\cO(1/r))/P_r]\simeq[\Omega_C^{r-1}/J_r],
\]
where $\Omega_C^{r-1}$ is Drinfeld space and a lattice is fixed in the determinant of the modified bundle. Indeed a lower modification of $\cO(1/r)$ is semistable because a destabilizing subbundle of rank $b<r$ would have slope at least $1/b>1/r$; an upper modification of $\cO^r$ is semistable exactly off the rational hyperplanes; and the frame torsors in families come from \cite[Cor.~II.2.20, Thm.~III.4.5]{FS}.

\begin{proposition}\label{prop:transport}
For every $r\ge1$ the pullbacks induce isomorphisms of algebras
\[
H^*_{\mathrm b}(P_r)\xrightarrow{\ \sim\ }H^*_{\mathrm b}(\cM_r)^{G_k}\xleftarrow{\ \sim\ }H^*_{\mathrm b}(J_r).
\]
\end{proposition}
\begin{proof}
By the projective bundle formula of \cite[\S5]{R}, valid in every rank, $H^b_{\mathrm b}(\cM_r)=\bigoplus_{0\le a<r}H^{b-2a}_{\mathrm b}(P_r)(-a)$, the summand $a=0$ being the image of pullback. The cyclotomic character has open image on $G_k$, so only that summand has invariants.

For the second map, restrict to a compact open uniform $U\subset J_r$. In the descent spectral sequence $H^s(U,H^a(\Omega_C^{r-1}))\Rightarrow H^{s+a}([\Omega_C^{r-1}/U])$, formed integrally and then rationalized, the bottom row is $H^*(U)$. On row $a>0$ a Galois element $g$ acts by $\chi_{\mathrm{cyc}}(g)^{-a}$ \cite[Thm.~1.1]{CDN}, \cite[\S2]{R}. Choosing $g$ with $\chi_{\mathrm{cyc}}(g)$ of infinite order, every differential into the bottom row vanishes. Hence pullback is injective on $H^*_{\mathrm b}(U)$, and so on $H^*_{\mathrm b}(J_r)$. Both sides have the same graded dimensions, since $H^*_{\mathrm b}(P_r)\cong H^*(\mathfrak{gl}_r)$ after extending scalars \cite[\S3.8]{BSSW}.
\end{proof}

Define $v_{r,j}\in H^{2j-1}_{\mathrm b}(P_r)$ for $j\ge2$ to be the class corresponding to $\lambda_{r,j}$, and set $v_{r,1}=\log N_r$.

Let $G=P_n\times P_d$. By \cite[Prop.~2.7.1(3)]{BMR}, $\Spd\Lhat$ classifies surjections $f\colon\cO(1/n)\twoheadrightarrow\cO(1/d)$. Put $\cY_C=[\Spd\Lhat/G]_C$.

\begin{proposition}\label{prop:geom}
In $H^*_{\mathrm b}(\cY_C)$ one has $v_{n,j}|_{\cY_C}=v_{d,j}|_{\cY_C}$ for $2\le j\le d$ and $v_{n,n}|_{\cY_C}=0$.
\end{proposition}
\begin{proof}
Over the projective bundle $\cT\to\cY_C$ of quotient lines of the target of $f$, modify both bundles at the same line. As in \cite[\S4]{R} this yields an exact sequence $0\to\ker f\to\cV_n\to\cV_d\to0$ of slope-zero bundles, classified together with its determinant lattices by a map $\cT\to B\Pi_n$ that is compatible with the four classifying maps to $BJ_r$ and $BP_r$. Pull back the relations of Lemma~\ref{lem:parab}, apply Proposition~\ref{prop:transport}, and descend from $\cT$ to $\cY_C$ using that pullback along a projective bundle is split injective.
\end{proof}

\subsection{Reflection}

As in Lemma~\ref{lem:product}, $\widehat\cO_L\cong W(\Lhat)[[x_1,\dots,x_c]]$ equivariantly for $P_n$: the ring is flat over $A$ and $\fm$-adically complete with perfect residue ring $C(T,\Lhat)$ \cite[Lem.~4.2.12, Prop.~4.5.6]{BMR}. By Lemma~\ref{lem:witt} there is a triangle $A\to\RG(S_n^0,\widehat\cO_L)\to\widehat Q[-n]$ in which $a\in\Zp^\times=P_n/S_n^0$ acts on the Witt line underlying $\widehat Q$ by $a^{\pm d}$.

Choose deep open uniform subgroups $U_r\subset P_r$, normal in $\Gamma_r$, with $N_n(U_n)\subset T_0$. Put $U=U_n\times U_d$ and $H'=T_0\times U_d$.

\begin{lemma}\label{lem:reflect}
\begin{enumerate}
\item Let $G'=N_n^{-1}(T_0)\times U_d$ and let $H^*_W$ denote cohomology with coefficients in $W(\cO^\flat)$. The maps $H^*(H',W(k))\to H^*(G',W(\Lhat))$, $H^*(H',W(C^\flat))\to H^*_W([\Spd\Lhat/G']_C)$ and $H^*(H',A)\to H^*(G',\widehat\cO_L)$ become isomorphisms after inverting $p$.
\item Base change $H^*(G',W(\Lhat))[1/p]\to H^*_W([\Spd\Lhat/G']_C)[1/p]$ is injective.
\item Consequently the images $c_{r,j}$ of the $v_{r,j}$ in $H^*(U,\widehat\cO_L)[1/p]$ satisfy $c_{n,j}=c_{d,j}$ for $2\le j\le d$ and $c_{n,n}=0$.
\item The natural map $H^*_{\mathrm b}(U_d)\otimes\Lambda(\xi)\to H^*(H',A)[1/p]$, with $\xi$ the logarithm on $T_0$, is injective.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) A topological generator $a$ of $T_0$ is central in $H'$ and acts on the upper row by $a^{\pm d}$. Hence $a^d-1$ annihilates the cohomology of $H'$ with coefficients in that row, and the cone of each comparison map is killed by $p^{1+v_p(d)}$, or $2^{2+v_2(d)}$ at $p=2$. Even without this, the cone is concentrated in degrees at least $n$, so each map is an isomorphism below degree $n$ and injective in degree $n$.

(2) By \cite[Cor.~3.6.8]{BMR}, lifted along the Witt filtration, the source is the fibre of $\varphi_q-1$ on the target. By (1) the target is $H^*(H',\Zp)\otimes W(C^\flat)[1/p]$ with Frobenius acting on the second factor. There $\varphi_q-1$ is surjective, by solving $x^q-x=y$ in $C^\flat$ and lifting through the Witt components.

(3) Map the relations of Proposition~\ref{prop:geom} to Witt coefficients over $C$, reflect them by (2), pass to $\widehat\cO_L$ and restrict to $U$.

(4) After extending constants to $\bar k$, \cite[Prop.~2.5.1, Cor.~2.5.9]{BSSW} provides a continuous equivariant additive retraction of $A$ onto the Witt vectors. Applied to $U_d$, with $T_0$ acting trivially, it detects the whole source.
\end{proof}

\subsection{Transfer and descent}

For a finite group $\bar G$, a finite $\bar G$-set $E$ and a commutative ring spectrum $Z$ with $\bar G$-action, let $t_E(Z)\in\pi_0Z^{h\bar G}$ be the composite of the unit, the diagonal to $\bigoplus_EZ$ and the fold map. Then $t_{E\sqcup E'}=t_E+t_{E'}$, $t_{E\times E'}=t_Et_{E'}$, and $t_E$ is compatible with inflation and with equivariant ring maps. Multiplication by $t_{\bar G}(Z)$ is restriction to $Z$ followed by transfer, and the opposite composite is the sum of the translates.

Let $\bar G_r=\Gamma_r/U_r$, $\bar G=\bar G_n\times_\Delta\bar G_d$, $Z_r=E_r^{hU_r}(*)$ and $Z_U=\Bhat^{hU}(*)$, so that $Z_r^{h\bar G_r}=D_r$ and $Z_U^{h\bar G}=\Ahat$.

\begin{lemma}\label{lem:transfer}
$t_{\bar G_r}(Z_r)=|\bar G_r|$ in $\pi_0D_r[1/p]$ and $t_{\bar G}(Z_U)=|\bar G|$ in $\pi_0\Ahat[1/p]$. Consequently
\[
\pi_*D_r[1/p]\cong(\pi_*Z_r[1/p])^{\bar G_r},\qquad \pi_*\Ahat[1/p]\cong(\pi_*Z_U[1/p])^{\bar G}.
\]
\end{lemma}
\begin{proof}
The ring $\pi_0D_r[1/p]$ is $\Qp$ \cite[Thm.~A]{BSSW}, so restriction to $Z_r$ is injective on it, and the restriction of $t_{\bar G_r}$ is $|\bar G_r|$. Inflating along $\bar G\to\bar G_r$ and mapping to $Z_U$ gives $t_{\bar G_r}(Z_U)=|\bar G_r|$. The $\bar G$-set $\bar G_n\times\bar G_d$ is free with $|\Delta|$ orbits, so $|\Delta|\,t_{\bar G}=|\bar G_n||\bar G_d|=|\Delta||\bar G|$.
\end{proof}

The groups $U_r$ and $U$ have finite cohomological dimension, so Lemma~\ref{lem:window} applies to $Z_r$ and $Z_U$. A deep central scalar $a\in U_r$, respectively $(a,a)\in U$, fixes $\pi_0$ and acts on $\pi_{2m}$ by $a^{\pm m}$ \cite[Lem.~2.6.1]{BSSW}, \cite[\S7]{R}. Only internal degree zero survives rationally, and with Lemma~\ref{lem:transfer}
\[
\pi_{-s}\Ahat[1/p]\cong H^s(\Gamma,\widehat\cO_L)[1/p],\qquad (R_r)_{-s}\cong H^s(\Gamma_r,\pi_0E_r)[1/p].
\]
The Galois group $\Delta$ acts on the division algebra by an inner automorphism and hence trivially on $H^*_{\mathrm b}(P_r)$. Let $u_{r,j}\in(R_r)_{1-2j}$ be the image of $v_{r,j}$. These classes generate $R_r$ freely as an exterior algebra, by the retraction argument of Lemma~\ref{lem:reflect}(4) applied to $U_r$ and the dimension count in \cite[Thm.~A]{BSSW}. We call them the \emph{adapted generators}.

\begin{theorem}\label{thm:completed}
Let $p$ be any prime and $n\ge3$. Let $\hat\tau\colon R_n\to\pi_*\Ahat[1/p]$ and $\hat\jmath\colon R_d\to\pi_*\Ahat[1/p]$ be induced by $D_n\to\LK dX\to\Ahat$ and by the unit. With $\hat z=\hat\tau(u_{n,1})$,
\[
\pi_*\Ahat[1/p]=\hat\jmath(R_d)\otimes\Lambda(\hat z),\qquad
\hat\tau(u_{n,i})=\begin{cases}\hat z&i=1,\\ \hat\jmath(u_{d,i})&2\le i\le d,\\0&i=n.\end{cases}
\]
\end{theorem}
\begin{proof}
The maps $E_n\to\Bhat\leftarrow E_d$ are equivariant, each source carrying the trivial action of the other factor \cite[Ex.~4.6.4, (5.2.2)--(5.2.3)]{BMR}. Since $\Gamma/S_n^0=\Gamma_d\times\Zp^\times$, taking $\bar G$-invariants in Lemma~\ref{lem:reflect}(1) gives
\[
\pi_*\Ahat[1/p]\cong H^*(\Gamma_d\times\Zp^\times,A)[1/p]=R_d\otimes\Lambda(\xi),
\]
under which $\hat\jmath$ is the inclusion and $\hat z=\xi$. The remaining formulas hold after restriction to $U$ by Lemma~\ref{lem:reflect}(3), and restriction is injective.
\end{proof}

\begin{corollary}\label{cor:generic}
If $p>n+1$, the conclusion of Theorem~\ref{thm:main} follows from Theorem~\ref{thm:completed} and \cite[Thm.~1.1]{F} alone.
\end{corollary}
\begin{proof}
By \cite[Thm.~1.1]{F}, $\pi_*L_0\LK dX$ has dimension $2^n$. Its subspace spanned by $j_d(R_d)$ and $zj_d(R_d)$ maps isomorphically onto $\pi_*\Ahat[1/p]$.
\end{proof}

\section{Further consequences of the rational comparison}\label{app:conseq}

\subsection{Consequences independent of Theorem~\ref{thm:rateq}}

Let $p$ be any prime, $n\ge3$, $B_*=\pi_*L_0\LK dX$ and $f\colon B_*\to\pi_*\Ahat[1/p]$, so that $f\tau_X=\hat\tau$ and $fj_d=\hat\jmath$. For a finite spectrum $F_0$, smashing with $F_0$ commutes with $L_0$ and $\LK d$, and $\tau_{Z\wedge F_0}=\tau_Z\otimes\pi_*L_0F_0$ on homotopy.

\begin{proposition}\label{prop:wedge}
$\ker\tau_X\subseteq(u_{n,n})$, so $\tau_X$ has rank at least $2^{n-1}$ and is injective in degrees $>-(2n-1)$. For every finite spectrum $F_0$ with $H_*(F_0;\Q)\ne0$, the spectrum $X\wedge F_0$ is not equivalent to $\bigvee_{I\subseteq\{1,\dots,n\}}\Sigma^{-|I|_w}L_{n-\max(I\cup\{1\})}S\wedge F_0$, where $|I|_w=\sum_{i\in I}(2i-1)$.
\end{proposition}
\begin{proof}
The first assertion follows from $\ker\hat\tau=(u_{n,n})$. For the second, let $b$ be the lowest degree in which $\pi_*L_0F_0$ is nonzero. Then $\tau_{X\wedge F_0}$ is nonzero in degree $b-3$. In the wedge, the summands of height less than $d$ are $K(d)$-acyclic and the others have rational homotopy only in degrees at least $b-1$, so the comparison map vanishes in degree $b-3$; compare \cite[\S8]{R}.
\end{proof}

\begin{proposition}\label{prop:dim}
If $L_dS\to X$ has a retraction, then $\dim_{\Qp}B_*\ge2^{d+1}+2^d-2$.
\end{proposition}
\begin{proof}
After $K(d)$-localization a retraction induces an $R_d$-linear map $r\colon B_*\to R_d$ with $rj_d=1$. By naturality $r\tau_X$ vanishes in negative degrees, since $L_0L_dS=H\Qp$. The elements $\tau_X(u_{n,i})-j_d(u_{d,i})$, $2\le i\le d$, lie in $\ker f$, so $r(\ker f)$ contains the ideal $(u_{d,2},\dots,u_{d,d})$, of dimension $2^d-2$. As $f$ is surjective onto a space of dimension $2^{d+1}$, the bound follows.
\end{proof}

\subsection{Intermediate attaching maps}

Now let $p>n+1$ and consider the filtration of $X$ constructed in \cite[\S2]{F}, with pieces $C_I=\Sigma^{-|I|_w}L_{n-\max I}S$ attached along products $y_I$ of classes $y_i\in\pi_{1-2i}D_n$. There are $2^d-2$ pieces with $2\le\max I\le d$.

\begin{proposition}\label{prop:inter}
Let $2\le\max I\le d$. The attaching map of $C_I$ to the preceding stage, in the unrefined filtration or in any refinement of its block, has infinite order. In a fixed block, the attaching maps of pieces of equal shift to the stage preceding the block are linearly independent over $\Zp$. Both statements persist after smashing with a finite spectrum $F_0$ with $H_*(F_0;\Q)\ne0$.
\end{proposition}
\begin{proof}
Let $W=\Lambda(u_{n,1},\dots,u_{n,d})\subseteq R_n$, on which $\tau_X$ is injective by Corollary~\ref{cor:generic}. Each $y_i$ with $i\le d$ lies in $W$ for degree reasons. The $2^d$ products $y_I$, $I\subseteq\{1,\dots,d\}$, are linearly independent \cite[\S2]{F} and therefore form a basis of $W$.

Let $G\to X\to X/G$ be the cofibre sequence of the preceding stage and $W_0\subset W$ the span of the products already attached. Rationally $X\to X/G$ is the quotient by $W_0$. The attaching map is the composite of $h\colon C_I\to X/G$ with $X/G\to\Sigma G$; the same applies to a nonzero $\Zp$-linear combination of such $h$ with common source. If this composite, smashed with $F_0$, were null, then $h\wedge F_0$ would lift to $X\wedge F_0$. For $b\ne0$ in $\pi_*L_0F_0$ the image of $1\otimes b$ under the lift would lie in $W\otimes\pi_*L_0F_0$ but not in $W_0\otimes\pi_*L_0F_0$. It would also lie in the kernel of $\tau_{X\wedge F_0}$, because $C_I$ is $K(d)$-acyclic. This is a contradiction.
\end{proof}
For $I=\{2\}$ even the component of the attaching map in $\Sigma L_dS$ has infinite order: after dividing out $\Sigma^{-1}L_dS$, the maps in rational degree $-3$ are unchanged, since $(R_d)_{-2}=0$.

\section{Semilinear constituents and further obstructions}\label{app:lines}

\subsection{Lines on a height stratum}

Let $p$ be odd, $r\ge2$ and $1\le h<r$, and let $A_r=\pi_0E_r(k)=W(k)[[x_1,\dots,x_{r-1}]]$ with its action of $P_r$. Put $I_h=(p,x_1,\dots,x_{h-1})$, $K_h=\Frac(A_r/I_h)$ and $x=x_h$. Let $\cL$ be the line on which $g$ acts through $\chi_g=\sigma_g'(0)$, so that $g(x)=\chi_g^{p^h-1}x$ in $K_h$, and let $\nu=\overline{N_r}$. In \S\ref{sec:assembly} one has $r=d$, $h=d-1$ and $K_h=K'$.

\begin{lemma}\label{lem:inv}
For every open subgroup $U\subset P_r$, $K_h^U=k$.
\end{lemma}
\begin{proof}
Let $a/b\in K_h^U$ with $a,b\in A_r/I_h$. In the open unit polydisc over an algebraically closed complete extension of $k$, choose a point $z$ with $x(z)b(z)\ne0$ and put $c_0=(a/b)(z)$. The series $a-c_0b$ vanishes at all points of the $U$-orbit of $z$ near $z$. By local orbit density \cite[\S5]{SO} its germ at $z$ vanishes, hence $a=c_0b$ \cite[\S6]{SO}. Comparing a nonzero coefficient of $b$ gives $c_0\in k$.
\end{proof}

\begin{lemma}\label{lem:sep}
If there is a nonzero $P_r$-equivariant $K_h$-linear map $\cL^{\otimes i}\otimes K_h(\nu^j)\to\cL^{\otimes i'}\otimes K_h(\nu^{j'})$, then $j\equiv j'\pmod{p-1}$.
\end{lemma}
\begin{proof}
Suppose $v=fe^{\otimes b}$, with $e$ a basis of $\cL$ and $f\in K_h^\times$, transforms by a character $\psi=\nu^{j-j'}$. The section $H=x\,e^{\otimes(1-p^h)}$ is invariant. Put $N=p^h-1$. Then $v^{\otimes N}H^{\otimes b}=f^Nx^b$ is invariant, hence lies in $k^\times$ by Lemma~\ref{lem:inv}. Taking $x$-adic valuations shows $N\mid b$. Now $vH^{b/N}$ is an element of $K_h^\times$ transforming by $\psi$. It is fixed by the open subgroup $\ker\psi$, so it is constant and $\psi=1$. Compare \cite[\S10]{FA}.
\end{proof}

As in \S\ref{sec:assembly}, $\cL^{\otimes i}\otimes K_h(\nu^j)$ is said to have \emph{class} $j\in\Z/(p-1)$. Let $A'=(A_r)_{I_h}$ with maximal ideal $\mathfrak a$. The module $\mathfrak a/\mathfrak a^2$ is filtered by lines of class $0$, via the spans of $p,x_1,\dots,x_i$.

\begin{lemma}\label{lem:serre}
For $J\subseteq\Z/(p-1)$ let $\mathcal S_J$ be the category of finitely generated $A'$-modules $\cN$ with semilinear $P_r$-action such that $\cN/\mathfrak a\cN$ has a finite equivariant filtration by lines with classes in $J$. Then $\mathcal S_J$ is a Serre subcategory of all finitely generated $A'$-modules with semilinear action. The same holds with $A_r/p$ in place of $A_r$. If $J\cap J'=\emptyset$, then $\mathcal S_J\cap\mathcal S_{J'}=0$.
\end{lemma}
\begin{proof}
Over $K_h$, the representations filtered by lines with classes in $J$ form a Serre subcategory, since lines are simple. Closure of $\mathcal S_J$ under quotients and extensions follows by right exactness of reduction. Each layer $\mathfrak a^i\cN/\mathfrak a^{i+1}\cN$ is a quotient of $(\mathfrak a/\mathfrak a^2)^{\otimes i}\otimes\cN/\mathfrak a\cN$. For a stable submodule $\cN'\subseteq\cN$, the Artin--Rees lemma gives $s$ with $\cN'\cap\mathfrak a^s\cN\subseteq\mathfrak a\cN'$, so $\cN'/\mathfrak a\cN'$ is a subquotient of $\cN/\mathfrak a^s\cN$. The last claim follows from Lemma~\ref{lem:sep} and Nakayama's lemma.
\end{proof}
In \S\ref{sec:assembly}, $\mathcal S=\mathcal S_{\Z/(p-1)}$ and $\mathcal S_0=\mathcal S_{\{0\}}$. For any such $J$, the spectra $Z$ with $(\pi_q\LK r(E_r\wedge Z))_{I_h}\in\mathcal S_J$ for all $q$ form a thick subcategory.

\subsection{Non-assembly at \texorpdfstring{$n=p$}{n = p}}

\begin{theorem}\label{thm:selfasm}
Let $n=p$ be odd. Then $\LK dD_n\notin\Thick\{D_d\}$ and $L_dD_n\notin\Thick\{L_0S,\dots,L_dS\}$. All differentials in \eqref{eq:ss} vanish.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:struct} the only nonzero terms of \eqref{eq:ss} are $A\otimes\omega^{\otimes i}$ in filtrations $0,1$ and $(Q/p)\otimes\omega^{\otimes i}$ in filtration $p+1$. The only possible differential is $d_p$ out of filtration $1$. Its source modulo $p$ and its target are free of rank one over $A/p$, of classes $0$ and $1$ at $I_1$. A nonzero equivariant map between them would remain nonzero after localizing at $I_1$, contradicting Lemma~\ref{lem:sep}. Thus $(\pi_{-p-1}\LK d(E_d\wedge D_n))_{I_1}$ has a filtration quotient outside $\mathcal S_{\{0\}}$, whereas the corresponding groups for $D_d$ lie in $\mathcal S_{\{0\}}$. Conclude as in the proof of Theorem~\ref{thm:assembly}.
\end{proof}
For $p=3$ this is the theorem of \cite{FA}.

\begin{theorem}\label{thm:thresh}
Let $n=p$ be odd and let $F_0$ be a nonzero finite $p$-local spectrum of type $t$. Then $L_d\LK nF_0\in\Thick\{L_0S,\dots,L_dS\}$ if and only if $t\ge d$. The same holds for membership of $\LK d\LK nF_0$ in $\Thick\{D_d\}$.
\end{theorem}
\begin{proof}
Write $\cT(Z)=\LK d(E_d\wedge Z)/p$ and $R=A/p$; multiplication by $p$ is null on $E_d/p$ as an $E_d$-module map \cite[\S2]{FA}.

Suppose $t<d$ and put $h=d-1$. The descent spectral sequence for $\cT(D_n)=Y/p$ has $E_2$-page $H^*(\cC\otimes^L_AR)\otimes\omega^{\otimes i}$, consisting of free $R$-lines of class $0$ in filtrations $0,1$ and of class $1$ in filtrations $n,n+1$. The only possible differentials have length $n$ and vanish by Lemma~\ref{lem:sep}. Hence each group of $\cN_*=\pi_*\cT(D_n)$ is free of rank two over $R$, filtered by one line of each class, and $\cN_*$ has projective dimension one over $\pi_*E_d$.

Let $\cW_*=\pi_*(E_d\wedge F_0)$. Realizing a length-one resolution of $\cN_*$ by free $E_d$-modules and tensoring with $E_d\wedge F_0$ shows that the natural pairing $\cN_*\otimes_{\pi_*E_d}\cW_*\to\pi_*\cT(D_n\wedge F_0)$ is injective. The support of $\cW_*$ is $V(I_t)$ \cite[\S6]{SO}, \cite[Prop.~3.3]{BHN}, so $\cW_*\otimes_AK_h\ne0$. Its constituents have class $0$, because $\cW_*/p$ embeds in $\pi_*\cT(F_0)$ and $F_0$ is finite. Reducing the source of the pairing modulo $I_h$ therefore exhibits a constituent of class $1$. By Lemma~\ref{lem:serre} for $R$, some $(\pi_q\cT(D_n\wedge F_0))_{I_h}$ lies outside $\mathcal S_{\{0\}}$, which excludes membership in either thick subcategory.

Suppose $t\ge d$. By Corollary~\ref{cor:dual}, $\LK dD_n$ is dualizable, so its tensor product $\LK d\LK nF_0$ with the compact object $\LK dF_0$ is compact and is a retract of $\LK dF_1$ for a finite spectrum $F_1$ of type at least $d$ \cite[Thm.~8.5]{HS}. On spectra of type at least $d$, $L_d$ agrees with $\LK d$. Thus $L_d\LK nF_0$ is a retract of $L_dF_1\in\Thick\{L_dS\}$.
\end{proof}

\subsection{The residue spectral sequence}

Let $n\ge p$, let $\kappa=E_d/\fm$, and consider the spectral sequence $H^s(\cC\otimes^L_Ak)\otimes\pi_t\kappa\Rightarrow\pi_{t-s}(\kappa\wedge D_n)$ furnished by Lemmas~\ref{lem:window} and~\ref{lem:ident}. Let $\mu_{p^d-1}\subset P_d$ act on $\Lie(\mathbb H_d)$ tautologically, and record its characters by exponents modulo $p^d-1$. On $V_k$ the exponents are $-p^i$, $1\le i<d$ \cite[\S8]{F}, and on $\ell$ the exponent is $\delta_d=(p^d-1)/(p-1)$. Writing $\varpi(I)=\sum_{i\in I}p^i$, the lines of $H^*(\cC\otimes^L_Ak)$ are indexed, for $\epsilon\in\{0,1\}$, by
\[
\begin{array}{c|c|c}
\text{index}&\text{filtration}&\text{exponent}\\\hline
I\subseteq\{1,\dots,d-1\},\ p-1\mid|I|&|I|+\epsilon&-\varpi(I)\\
0\in I'\subseteq\{0,\dots,d-1\},\ p-1\mid|I'|&2d+1-|I'|+\epsilon&\varpi(I')
\end{array}
\]
where $I'$ is the complement of the index set of a wedge in $\bigwedge^bV_k$. These exponents are distinct, and $1+p\Zp$ acts trivially on each line.

\begin{proposition}\label{prop:digits}
For odd $p$ and $n\ge p$, $\dim_k\pi_0(\kappa\wedge D_n)\ge1+\binom{n-3}{p-3}$. In particular $\LK dD_n\not\simeq D_d\vee\Sigma^{-1}D_d$. If $p-1\nmid2d$ or $d<\delta_{p-1}+\frac{p-1}2$, the spectral sequence collapses and $\dim_k\pi_q(\kappa\wedge D_n)=\sum_{p-1\mid j}\binom dj$ for all $q$.
\end{proposition}
\begin{proof}
A generator of $\mu_{p^d-1}$ acts on the spectral sequence: lift eigenparameters of $\fm$ and let it act semilinearly on the Koszul complex defining $\kappa$. It acts on $\pi_2\kappa$ with exponent $\pm1$, so a differential of length $2a+1$ requires exponents differing by $\pm a$.

Within one family, two lines with $|I_2|-|I_1|=g>0$ have $a\le g/2$. If $v\ge g$ is the largest index where they differ, then $g/2<p^v-\sum_{1\le i<v}p^i\le|\varpi(I_2)-\varpi(I_1)|\le(p^d-1)/2$. Lines of equal size are too close for a differential.

Between the families, parity forces equal $\epsilon$ and $a=d-\frac12(|I|+|I'|)$. The sum $\varpi=\varpi(I)+\varpi(I')$ satisfies $p^d-1-\varpi\ge(p-1)d-|I|-|I'|\ge2a$, so the only possible relation is $\varpi=a$. This excludes every $I'$ containing $d-1$, as $p^{d-1}>d$. There are $\binom{d-2}{p-3}$ such $I'$ of size $p-1$; with $\epsilon=1$ they lie in even filtration and contribute to $\pi_0$, together with the unit in filtration $0$, which is a permanent cycle.

Finally $\varpi=a$ implies $p-1\mid2d$, by doubling and reducing modulo $p-1$, and $d\ge\delta_{p-1}+\frac{p-1}2$, by minimizing $\varpi(I')$.
\end{proof}

\section{Determinant twists}\label{app:twist}

The frame behind Lemma~\ref{lem:ell} exists on every stratum. This appendix records it and its consequences for invertible spectra twisted by the reduced norm. Let $p$ be odd and $n\ge2$, and write $G=P_n$, $\nu=\overline{N_n}$ and $\delta_i=(p^i-1)/(p-1)$. We use the notation of \cite[\S3]{FG}: for $1\le m<n$ put $r=n-m$, $A_m=k[[u_m,\dots,u_{n-1}]]$, $x=u_m$, $B_m=A_m[1/x]$, with $k$ a sufficiently large finite field, and $g(x)=\chi_g^{p^m-1}x$.

\subsection{A frame with a simple pole}

Let $S_1=k[[s_1,\dots,s_r]]$ be the integral model of the cover of $A_m$ marking a basis of the \'etale $p$-torsion, where $s_i=t_i^{p^m}$ for lifted coordinates $t_i$, and for $b\in\Fp^r$ let $s_b$ be the $p^m$th power of the corresponding combination of the $t_i$. Let $a_0$ be the linear coefficient of the connected marking, so $a_0^{p^m-1}=x$ and $g(a_0)=\chi_ga_0$ \cite[\S3]{FG}. Put $C_1=(S_1[a_0]/(a_0^{p^m-1}-x))[1/x]$.

\begin{proposition}\label{prop:frame}
There is $w\in S_1$ with $w^{p-1}=x$ such that $\vartheta=a_0^{\delta_m}/w\in C_1^\times$ satisfies $\vartheta^{p-1}=1$ and $g(\vartheta)=\nu(g)\vartheta$. For $1\le j\le p-2$,
\[
\vartheta^j=x^{-1}a_0^{j\delta_m}w^{p-1-j},
\]
so $\vartheta^{\pm j}$ has at most a simple pole along $x=0$, also in the integral models of all deeper marking levels.
\end{proposition}
\begin{proof}
The division identity of \cite[\S3]{FG} gives $x=U_0\prod_{b\ne0}s_b$ with $U_0\in S_1^\times$. For $c\in\Fp^\times$ the ratio $s_{cb}/s_b$ is a unit, so $x$ is a unit times $(\prod_Ds_{b_D})^{p-1}$, the product running over lines $D\subset\Fp^r$. After extending $k$ to extract a root of the residue of that unit, Hensel's lemma provides $w$.

The coordinates $t_i$ transform by $\sigma_g^{-1}$, so $g(s_b)/s_b$ is a unit with residue $\bar\chi_g^{-p^m}$ and $g(w)/w$ is a unit with residue $\bar\chi_g^{-p^m\delta_r}$. The ratio $g(\vartheta)/\vartheta=\chi_g^{\delta_m}w/g(w)$ lies in $S_1^\times$ and is a $(p-1)$st root of unity, hence equals its residue $\bar\chi_g^{\delta_m+p^m\delta_r}=\bar\chi_g^{\delta_n}=\nu(g)$. On deeper levels $w$ and $a_0$ remain integral in the models $A'$ of \cite[\S3]{FG}.
\end{proof}

\begin{proposition}\label{prop:which}
Let $\psi\colon G\to k^\times$ be a continuous character. Some finite joint marking level, or some further equivariant finite cover of $p$-power degree, carries a unit transforming by $\psi$ if and only if $\psi$ is a power of $\nu$. For nontrivial $\psi$ no such unit lies in the integral lattice $eA'$ of a deeper level.
\end{proposition}
\begin{proof}
One direction is Proposition~\ref{prop:frame}. Conversely, the norm of such a unit down to $C_1$ along a cover of degree $p^b$ is a unit transforming by $\psi^{p^b}$, and a suitable power recovers $\psi$. Let $v\in C_1^\times$ transform by $\psi$. As in Lemma~\ref{lem:inv}, $B_m^G=k$. The characteristic polynomial of $v^{|k^\times|}$ over $B_m$ therefore has coefficients in $k$, and $v$ is algebraic over $k$. Now $C_1$ is the product of the $p-1$ domains cut out by $a_0^{\delta_m}=\zeta w$, $\zeta\in\Fp^\times$; each is a domain after any extension of constants, being Eisenstein at $(s_1)$. Hence $v$ is constant on each component. Since $\ker\nu$ preserves the components and fixes constants, $\psi$ factors through $\nu$.

The same argument shows that any such unit $v$ at a deeper level has finite order. If $v\in eA'$, then also $v^{-1}\in eA'$. The ring $eA'$ is local with residue field $k$, on which $G$ acts trivially, so $\psi=1$.
\end{proof}

\subsection{Finiteness}

\begin{theorem}\label{thm:twistfin}
\begin{enumerate}
\item For every coefficient module $M_0$ over $A_m$ in the class allowed in \cite[\S3]{FG}, every $j$ and every $i$, the group $H^i(G,M_0\otimes k(\nu^j))$ is finite.
\item Let $X$ be an invertible $K(n)$-local spectrum whose completed Morava module $E^\vee_*X=\pi_*\LK n(E_n\wedge X)$ satisfies $(E^\vee_*X)/p\cong\Sigma^b(E_*/p)\otimes k(\nu^j)$ as a $P_n$-module. Then $\pi_i\LK n(X\wedge F_0)$ is finitely generated over $\Zp$ for every $i$ and every finite spectrum $F_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Follow the downward induction on $m$ in \cite[\S11]{FG}, for all $j$ simultaneously, and put $M_1=M_0\otimes k(\nu^j)$. At $m=n$ the module is finite. For $m<n$ and a deep level $U$, multiplication by $\vartheta^{-j}$ identifies $B_U\otimes M_0$ with $B_U\otimes M_1$ equivariantly, with bounded poles in both directions. Thus $H^i(G,B_U\otimes M_1)$ is countable, and by finite descent so is $H^i(G,M_1[1/x])$. The layers of $x^{-a}M_1/M_1$ are twisted coefficients at height $m+1$, with finite cohomology by induction. Hence $H^i(G,M_1)$ is countable. Being compact Hausdorff, it is finite. Since $[G:\ker\nu]$ is prime to $p$, it follows also that $H^i(\ker\nu,M_0)$ is finite, its isotypic components being the groups $H^i(G,M_0\otimes k(\nu^j))$.

(2) By (1) and the Hochschild--Serre sequence for the Galois quotient, $H^s(\Gamma_n,E^\vee_t(X/p))$ is finite. This is the $E_2$-page of the $K(n)$-local Adams spectral sequence for $X/p$ \cite[Thm.~4.3]{BH}, which by descendability of $E_n$ converges strongly with a horizontal vanishing line on a finite page \cite[Cor.~4.4]{Mat}, \cite[\S12]{FG}. So $\pi_i(X/p)$ is finite, and $\pi_iX$ is finitely generated by \cite[\S12]{FG}. The case of general $F_0$ follows by induction on cells.
\end{proof}
This applies to all powers of the determinant sphere and to the Gross--Hopkins dual \cite{BBGS}, and, by Lemma~\ref{lem:lift}, to the invertible spectrum $\cJ_d$ of \S\ref{sec:attaching}, whose residue $\pm n\equiv\pm1$ is nontrivial.

\subsection{Thick subcategories}

In the rest of this appendix $E=E_n(\F_{p^n})$, $R=\pi_0E/p$ and $K_1=\Frac R$.

\begin{proposition}\label{prop:agree}
Let $\cX$ be a collection of invertible $K(n)$-local spectra and $X$ an invertible spectrum in $\Thick(\cX)$. Then $(E^\vee_*X)/p\cong\Sigma^a(E^\vee_*Y)/p$ as graded $P_n$-modules for some $Y\in\cX$ and $a\in\Z$. In particular the residue $j\in\Z/(p-1)$ in Theorem~\ref{thm:twistfin}(2) is an invariant, and no invertible spectrum of one residue lies in the thick subcategory generated by those of other residues.
\end{proposition}
\begin{proof}
Apply the constituent test of \cite[\S10]{FA} to $Z\mapsto K_1\otimes_RE^\vee_i(Z/p)$: the generic line of $X$ is isomorphic to a generic line of some $Y$. It remains to lift such an isomorphism. Let $f=a_1/b_1\in K_1^\times$, in lowest terms, express an equivariant isomorphism between the generic fibres of two free rank-one $R$-modules with semilinear action. Then $g(f)/f\in R^\times$ for all $g$, so the ideals $(a_1)$ and $(b_1)$ are $G$-stable. By \cite[\S1]{SO} the only possible radical of a nonzero proper invariant principal ideal of $R$ is $(u_1)$, since such a radical has height one. Hence $f\in u_1^cR^\times$, and adjusting by the invariant Hasse section in $\cL^{\otimes(1-p)}$ gives an integral isomorphism up to a power of $\cL$, which is absorbed in the shift $a$. The last sentence follows from Lemma~\ref{lem:sep}.
\end{proof}

\begin{proposition}\label{prop:family}
There are invertible $K(n)$-local spectra $T_j$, $j\in\Z/(p-1)$, with $E^\vee_*T_j\cong E_*\langle[\nu]^j\rangle$, where $[\nu]$ is the Teichm\"uller lift of $\nu$, such that $T_0\simeq D_n$ and $T_i\otimes T_j\simeq T_{i+j}$. The assignment $J\mapsto\Thick\{T_j:j\in J\}$ embeds the power set of $\Z/(p-1)$ into the poset of thick subcategories. Each $\pi_iT_j$ is finitely generated, and finite if $p-1\nmid nj$.
\end{proposition}
\begin{proof}
Let $T=E^{h\ker\bar\nu}$, where $\bar\nu$ extends $\nu$ to the full Morava stabilizer group. Then $E^\vee_*T=\operatorname{Map}(\Fp^\times,E_*)$ with $(gf)(z)=g(f(\bar\nu(g)^{-1}z))$ \cite[Cor.~2.18]{BBGS}. Split $T$ by the idempotents $\frac1{p-1}\sum_{a\in\Fp^\times}[a]^jR_a$, $(R_af)(z)=f(za)$. The summand $T_j$ has Morava module generated by $z\mapsto[z]^{-j}$. The multiplicative structure and invertibility are detected on Morava modules. The embedding follows from Proposition~\ref{prop:agree}. If $p-1\nmid nj$, a central $\zeta\in\mu_{p-1}$ acts on $E^\vee_0T_j$ by $\zeta^{nj}\ne1$ and kills its cohomology, while all other internal degrees contribute only torsion \cite[Lem.~2.6.1]{BSSW}.
\end{proof}

\begin{theorem}\label{thm:inter}
Let $J_1,J_2\subset\Z/(p-1)$ be disjoint and, for $a=1,2$, let $\cC_a$ be the thick subcategory generated by a nonempty family of invertible spectra as in Theorem~\ref{thm:twistfin}(2) with residues in $J_a$. Then $\cC_1\cap\cC_2$ is the category of compact $K(n)$-local spectra.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:serre} at $I_{n-1}$. Every $Z\in\cC_a$ has $(E^\vee_iZ)_{I_{n-1}}\in\mathcal S_{J_a}$. If $Z$ lies in both, these modules vanish, so by \cite[\S1]{SO} the support of $E^\vee_*Z$ is contained in $V(I_n)$. By the support classification \cite[Thm.~4.9]{BHN}, \cite[\S6]{SO}, $Z$ lies in the thick tensor ideal generated by a compact object and is compact. Conversely, for compact $W$ and invertible $Y$, the compact object $Y^{-1}\otimes W$ is a retract of $\LK nF_0$ with $F_0$ finite \cite[Thm.~8.5]{HS}, so $W\in\Thick\{Y\}$.
\end{proof}

\end{document}